\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[margin=1.05in]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{booktabs,array,enumitem,xcolor}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[colorlinks=true,linkcolor=blue!50!black,
            citecolor=green!38!black,urlcolor=blue!55!black]{hyperref}
\usepackage[capitalise,nameinlink,noabbrev]{cleveref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\HT}{\operatorname{HT}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\eps}{\varepsilon}
\newcommand{\OK}{\mathcal O}
\newcommand{\ssr}{\mathrm{ss}}
\newcommand{\eff}{\mathrm{eff}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\DO}{\mathrm{DO}}
\allowdisplaybreaks[2]
\hypersetup{pdftitle={Hilbert Modularity of Finite-Field Hypergeometric Functions I: Deep-Cusp Results for Prime Denominators},pdfauthor={Mohit Tripathi and Ankush Goswami}}

\begin{document}
\title[Hilbert modularity of finite-field hypergeometric functions]
{Hilbert Modularity of Finite-Field Hypergeometric Functions I: Deep-Cusp Results for Prime Denominators}
\author{Mohit Tripathi}
\address{Department of Mathematics and Statistics, Texas Tech University, Lubbock, Texas 79409, USA}
\email{mohit.tripathi@ttu.edu}
\email{mohittripathi411@gmail.com}
\author{Ankush Goswami}
\address{School of Mathematical and Statistical Sciences, The University of Texas Rio Grande Valley, Texas, USA}
\email{ankushgoswami3@gmail.com}
\date{}
\begin{abstract}
Let $p\ge5$ be prime, let $1\le m\le p-1$, and set
$HD_{p,m}=(\{m/p,1-m/p\};\{1,1\})$,
$F_p=\Q(\zeta_p)$, and $K_p=F_p^+$.
For every rational specialization
$\xi=A/B\in\Q\setminus\{0,1\}$ in lowest terms satisfying
$p^3\mid A$ or $p^3\mid(B-A)$, we establish Hilbert modularity
of McCarthy's normalized finite-field ${}_2F_1^\star$ values.
More precisely, there exists a cuspidal Hilbert eigenform of
parallel weight two over $K_p$ such that, at every good prime
$\mathfrak P$ of $F_p$ above a prime $\mathfrak q$ of $K_p$,
\[
 \mathcal F_{\mathfrak P}(HD_{p,m};\xi)
 =\alpha_{\mathfrak q}^{\,f}+\beta_{\mathfrak q}^{\,f},
\]
where $f=[k_{\mathfrak P}:k_{\mathfrak q}]\in\{1,2\}$ is the residue
field degree and $\alpha_{\mathfrak q},\beta_{\mathfrak q}$ are the
normalized Hecke roots. In particular, the finite-field value equals
the Hecke eigenvalue when $f=1$.
We establish the exact Gauss-sum normalization and identify the
quadratic character associated with $F_p/K_p$ as the twist relating
the chosen Euler realization to the labelled factor of the untwisted
real-multiplication Jacobian. For $v_p(\xi)\ge3$, we show that the
special fibre of the stable model consists of two rational components
meeting at $(p+1)/2$ nodes. The resulting toric reduction supplies
the ordinary quotient required for the modularity-lifting theorem of
Skinner--Wiles. The involution $\xi\mapsto1-\xi$ treats the other
deep cusp. These results were autoformalized and verified in Lean by AxiomProver.
\end{abstract}
\maketitle
\section{Introduction and statement of results}\label{sec:intro}

Finite-field hypergeometric functions frequently arise as traces of
Frobenius on the \`etale cohomology of algebraic varieties
\cite{MilneLEC}. A natural question
is whether these traces can be identified with Hecke eigenvalues of
modular forms. The finite-field functions introduced by Greene
\cite{Greene} and developed by Katz~\cite[Chapter~8]{KatzESDE},
McCarthy~\cite[Definition~1.4]{McCarthyFF}, and
Beukers--Cohen--Mellit~\cite[Definition~1.1]{BCM} provide arithmetic
counterparts of classical hypergeometric functions and their Euler
integrals~\cite[Chapter~2]{AndrewsAskeyRoy}. The rigidity of the
classical hypergeometric local system supplies the geometric
prototype~\cite{Riemann,BeukersHeckman,KatzRigid}. Their geometric
realizations are naturally expressed in terms of hypergeometric
motives~\cite{RobertsRV}. We use the normalized finite sums and the
rank-two motivic realizations of Golfieri Madriaga, Pacetti, and
Rodriguez-Villegas (GPRV)~\cite{GPRV}.

The Legendre family $E_t:y^2=x(x-1)(x-t)$ gives a familiar example:
a suitably normalized finite-field hypergeometric value computes its
Frobenius trace~\cite{Greene,OnoGaussian}. For rational $t$, the
modularity of elliptic curves over $\Q$ identifies this trace with
the coefficient of a weight-two modular form
\cite{Wiles,TaylorWiles,BCDT}. In this paper we consider the analogous
problem for a rank-two hypergeometric family over a real cyclotomic
field, where modularity must be proved for the specializations under
consideration.

Several other connections between hypergeometric functions and modular
forms are known. Allen--Grove--Long--Tu construct associated modular
forms for certain hypergeometric data of lengths three and four using
elliptic functions, formal groups, and supercongruences~\cite{AGLT1}.
They also use well-poised identities to study four-dimensional Galois
representations over cyclotomic fields and their automorphic
extensions~\cite{AGLT2}. Grove--Long--Rosen--Tu obtain further
examples, including forms associated with rigid Calabi--Yau
threefolds~\cite{AGLT3}. Related modularity results appear in
\cite{DPVZ,Naskrecki}; hypergeometric expressions for Hecke data are
developed in \cite{GroveDM,HLLT}.

Finite-field trace identities provide another approach. McCarthy
expresses elliptic-curve Frobenius traces in terms of hypergeometric
values~\cite{McCarthyTrace}, while Barman--Saikia--McCarthy obtain
summation identities and special values by counting points on
hyperelliptic curves~\cite{BarmanSaikiaMcCarthy}.
McCarthy--Papanikolas relate a hypergeometric value to Hecke
eigenvalues of a genus-two Siegel eigenform~\cite{McCarthyPapanikolas},
and Maity--Barman obtain finite-field formulas for coefficients of
certain eta-quotient eigenforms~\cite{MaityBarman}.
Tripathi--Meher derive ${}_4F_3$ summation formulas through
finite-field Appell functions and relate special values to elliptic
curves~\cite{TripathiMeher}. McCarthy--Tripathi establish
root-of-unity splitting identities in the finite-field, $p$-adic,
and classical settings, with applications to modular-form
coefficients~\cite[Theorem~2.1 and Corollary~2.3]{McCarthyTripathi}.
Our setting differs in that the parameter varies through an explicit
family of rank-two representations over $K_p$, and we prove
modularity on a specified set of rational specializations.

Let $p\ge5$ be prime. For $1\le m\le p-1$, consider the symmetric
hypergeometric datum
\begin{equation}\label{eq:intro-family}
 HD_{p,m}=\left(\left\{\frac mp,1-\frac mp\right\};\{1,1\}\right),
 \qquad 1\le m\le p-1.
\end{equation}
Put $F_p=\Q(\zeta_p)$, $K_p=F_p^+$, and
$U=\mathbf P^1\setminus\{0,1,\infty\}$, so that
$U(\Q)=\Q\setminus\{0,1\}$. The local monodromy at infinity has
eigenvalues $\zeta_p^m$ and $\zeta_p^{-m}$; their sum generates
$K_p$. The rank-two cohomological realization has labelled
Hodge--Tate weights $\{0,1\}$, as expected for parallel weight two.

For $\xi\in U(\Q)$ and a prime $\mathfrak P\nmid p$ of $F_p$ at which
$\xi$ and $1-\xi$ are units, let
$\mathcal F_{\mathfrak P}(HD_{p,m};\xi)$ be McCarthy's normalized
finite-field hypergeometric value defined in
\eqref{eq:mccarthy-ranktwo}. Its agreement with the GPRV sum and the
corresponding motivic Frobenius trace is established in
\Cref{prop:mccarthy-gprv,lem:mccarthy-euler,prop:GPRVinputs}.
We use the geometric-Frobenius and cohomological conventions fixed in
\Cref{rem:automorphic-dictionary}. The precise definition of Hilbert
modularity for these values is given in
Definition~\ref{def:ff-hilbert-modular}.

Our first theorem establishes modularity at the two deep cusps.

\begin{theorem}\label{thm:intro-main}
Let $p\ge5$ be prime, let $1\le m\le p-1$, and let
$\xi=A/B\in U(\Q)$ be in lowest terms. Suppose that
\[
 p^3\mid A\qquad\text{or}\qquad p^3\mid(B-A).
\]
Then the finite-field hypergeometric family attached to $HD_{p,m}$
is Hilbert modular over $K_p$ at $\xi$. More precisely, there is
a parallel-weight-two cuspidal Hilbert eigenform $\Pi_{p,m,\xi}$
over $K_p$ such that
\[
 \mathcal F_{\mathfrak P}(HD_{p,m};\xi)
 =\alpha_{\mathfrak q}(\Pi_{p,m,\xi})^f
  +\beta_{\mathfrak q}(\Pi_{p,m,\xi})^f
\]
whenever $\mathfrak q\nmid p$, $\mathfrak P\mid\mathfrak q$, and
$v_{\mathfrak P}(\xi)=v_{\mathfrak P}(1-\xi)=0$. Here
$f=[k_{\mathfrak P}:k_{\mathfrak q}]\in\{1,2\}$, and
$\alpha_{\mathfrak q}(\Pi_{p,m,\xi})$ and
$\beta_{\mathfrak q}(\Pi_{p,m,\xi})$ are the roots of
\[
 X^2-a_{\mathfrak q}(\Pi_{p,m,\xi})X+N\mathfrak q,
 \qquad N\mathfrak q=\#k_{\mathfrak q}.
\]
In particular, when $f=1$,
\[
 \mathcal F_{\mathfrak P}(HD_{p,m};\xi)
 =a_{\mathfrak q}(\Pi_{p,m,\xi}).
\]
All equalities use the fixed algebraic coefficient embedding in
the motivic comparison.
\end{theorem}

The next theorem identifies the automorphic representation of the
real-multiplication (RM) factor and the quadratic twist relating it
to the effective hypergeometric realization.

\begin{theorem}\label{thm:intro-RM-automorphy}
Under the hypotheses of Theorem~\ref{thm:intro-main}, let $\eta_p$
be the quadratic Hecke character of $K_p$ associated with $F_p/K_p$.
There exist a cuspidal Hilbert automorphic representation $\pi$ of
parallel weight two over $K_p$, a number field $E$ containing the
chosen images of $K_p$ and the Hecke fields of $\pi$ and
$\pi\otimes\eta_p$, and a place $\lambda_0$ of $E$ above $p$.
Choose the embeddings and $\lambda_0$ compatibly with the $p$-adic
isomorphism supplied by modularity lifting. After the corresponding
extensions of coefficients, the following assertions hold:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item The labelled cohomological RM factor satisfies
\[
 W_{A_p(\xi),\lambda_0}^{(m)}\simeq
 r_{\pi,\lambda_0}^{\mathrm{coh}}.
\]
\item For every coefficient prime $\lambda$ of $E$, the effective
hypergeometric realization satisfies
\[
 \rho^{\eff}_{p,m,\xi,\lambda}\simeq
 r_{\pi\otimes\eta_p,\lambda}^{\mathrm{coh}}.
\]
\end{enumerate}
Here $A_p(\xi)$ is the untwisted plus RM Jacobian, and
$W_{A_p(\xi),\lambda_0}^{(m)}$ is obtained by extending scalars
from the labelled factor at the unique prime $\mathfrak p$ of $K_p$
above $p$. In particular, one may take
$\Pi_{p,m,\xi}=\pi\otimes\eta_p$ in
Theorem~\ref{thm:intro-main}.
\end{theorem}

The residue degree in theorem \ref{thm:intro-main} is essential. If $f=1$,
the hypergeometric value is the Hecke eigenvalue. If $f=2$, it is
the trace of the square of Frobenius. Indeed, if
$X^2-a_{\mathfrak q}X+N\mathfrak q$ is the Hecke polynomial, then
\[
 \alpha_{\mathfrak q}^2+\beta_{\mathfrak q}^2
 =a_{\mathfrak q}^2-2N\mathfrak q,
 \qquad
 \operatorname{tr}\bigl(\operatorname{Sym}^2\Frob_{\mathfrak q}\bigr)
 =a_{\mathfrak q}^2-N\mathfrak q.
\]
Thus the trace of Frobenius squared is not the trace on the
symmetric-square representation.

The case $p=5$, $m=1$, and $\xi=125$
illustrates the main theorem for primes of
relative residue degrees one and two.
The corresponding hypergeometric values
and point counts are given in
\Cref{ex:p5-numerical-check}.

The geometry underlying the proof comes from Darmon's
real-multiplication family~\cite{DarmonFibres,DarmonRigid}.
Darmon--Mestre construct an isogeny between the plus Jacobians at
$t$ and $1-t$~\cite[Proposition~2.3]{DarmonMestre}. The appendix
of Pacetti and Rodriguez-Villegas to Golfieri Madriaga--Pacetti
identifies the Euler realization with this plus family up to a
cyclotomic quadratic twist
\cite[Theorem~A.4, Corollary~A.5 and Remark~15]{GMPFermat}.
For the Euler descent chosen here, we determine this twist as the
character of $F_p/K_p$ and fix the corresponding RM coefficient
label~(\Cref{thm:RMgeneral,cor:prime-exact-twist}).

Previous modularity results for the plus family also play an
important role. Darmon proves modularity at certain Fermat
specializations using Skinner--Wiles
\cite[Theorem~2.9(1) and its proof]{DarmonRigid}.
Azon proves plus-family modularity at the depth-three threshold
using toric reduction and Skinner--Wiles
\cite[Definition~4.1 and Theorem~5.6]{AzonDarmon}.
The latter argument is stated under an additional hypothesis
requiring a rational prime $q\ne p$ with
$v_q(s_0(s_0-1))>0$~\cite[\S5]{AzonDarmon}.
Our stable-model calculation supplies the required ordinary
quotient on the rational depth-three locus, including parameters
outside that hypothesis, such as $p=5$ and $\xi=125/126$;
see \Cref{rem:Azon-priority}. In addition, we identify the
McCarthy-normalized hypergeometric values with the corresponding
Hilbert Hecke traces, including primes of relative residue degree
two.

We briefly describe the proof. First, we compare McCarthy's
Gauss-sum normalization with the GPRV finite sum and compute the
Euler-curve trace directly~\cite[Definition~1.4]{McCarthyFF}
\cite[equation~(34)]{GPRV}. Next, rigidity identifies the
geometric hypergeometric local system with a labelled factor of
Darmon's RM Jacobian~\cite{KatzRigid}
\cite[Proposition~3.2]{DarmonFibres}; the arithmetic comparison
gives the quadratic twist of $F_p/K_p$. For $v_p(\xi)\ge3$,
an explicit stable model has two rational components meeting in
$(p+1)/2$ nodes. Its purely toric Jacobian reduction yields the
nearly ordinary quotient needed for Skinner--Wiles. The
involution $\xi\mapsto1-\xi$ treats the other cusp. Finally,
the residual semisimplification $\mathbf1\oplus\bar\eps_p$,
the ordinary quotient, and the determinant calculation allow us
to apply Skinner--Wiles~\cite[Theorem~A, \S4.5]{SkinnerWiles}.
Duality, the quadratic twist, and compatibility of the Galois
representations give the stated trace identities
(\Cref{prop:SW-checklist,thm:prime,lem:promotion}).

Section~\ref{sec:hgm} fixes the notation and collects the
finite-field, motivic, and Galois inputs. In Section~\ref{sec:proofs}
we establish the arithmetic comparison, construct the stable model,
verify the lifting hypotheses, and prove the main theorems.
Appendix~\ref{app:scaling} records the scaling calculation.

\section{Notation and preliminaries}\label{sec:hgm}

The proof requires consistent conventions for Gauss-sum traces,
effective cohomological realizations, and covariant Tate
representations of RM Jacobians. We fix these conventions before
applying modularity lifting.

\begin{definition}[Hilbert modularity of the hypergeometric trace]\label[definition]{def:ff-hilbert-modular}
Let $S\subset U(\Q)$.  The finite-field hypergeometric family attached
to $HD_{p,m}$ is \emph{Hilbert modular over $K_p$ on $S$} if, for
each $\xi\in S$, there is a parallel-weight-two cuspidal Hilbert
eigenform $\Pi_{p,m,\xi}$ over $K_p$ with the following property.
For every prime $\mathfrak q\nmid p$ of $K_p$ and every
$\mathfrak P\mid\mathfrak q$ of $F_p$ satisfying
$v_{\mathfrak P}(\xi)=v_{\mathfrak P}(1-\xi)=0$, the cohomological
Galois representation of $\Pi_{p,m,\xi}$ is unramified at
$\mathfrak q$ and
\[
 \mathcal F_{\mathfrak P}(HD_{p,m};\xi)
 =\operatorname{tr}\!\left(
 r^{\mathrm{coh}}_{\Pi_{p,m,\xi},\lambda}
 (\Frob_{\mathfrak q}^{\,f})\right)
 =\alpha_{\mathfrak q}^f+\beta_{\mathfrak q}^f,
 \qquad f=f(\mathfrak P/\mathfrak q).
\]
Here $\lambda$ is any coefficient prime away from the residue
characteristic, and $\alpha_{\mathfrak q},\beta_{\mathfrak q}$ are
the cohomological Frobenius roots.  The equality is taken in a common
algebraic coefficient field with the embeddings fixed.
\end{definition}

\subsection{Notation and the arithmetic conventions}\label{ss:notation}
We use the following notation throughout.  Let $N\ge3$ be the denominator. Whenever $(m,N)=1$, we choose the unique representative $m$ of its residue class satisfying
\[
1\le m\le N-1.
\]
Thus
\[
HD_{N,m}=\left(\left\{\frac mN,1-\frac mN\right\};\{1,1\}\right),\qquad (m,N)=1.
\]
This convention distinguishes the cyclotomic datum, which depends only on $m\bmod N$, from the classical parameter $a=m/N$ appearing in the differential equation below.
We write
\[
K_N=\Q(\zeta_N)^+,\qquad F_N=\Q(\zeta_N).
\]
For prime-power denominators, we write $N=p^a$, with $a\ge1$,
where $p$ is the denominator prime. We reserve $\ell$ for an
auxiliary residual or lowering prime and $\lambda$ for a coefficient
prime above $\ell$. We write a rational specialization as
\[
\xi=A/B\in\Q\setminus\{0,1\},\qquad \gcd(A,B)=1.
\]
For a field $L$, put $U(L)=L\setminus\{0,1\}$, the $L$-points of
$U=\mathbf P^1\setminus\{0,1,\infty\}$. We call a specialization
over $L$ \emph{nonsingular} if it belongs to $U(L)$. If
$\mathfrak P\nmid N$ is a prime of $F_N$, we call $\mathfrak P$
\emph{good for $\xi$} when
\[
v_{\mathfrak P}(\xi)=v_{\mathfrak P}(1-\xi)=0.
\]
This is the good-unit condition for the normalized GPRV sum and Frobenius-trace formula~\cite[Theorem~8.15]{GPRV} used below.
The effective GPRV cohomological realization is denoted
$
\rho^{\eff}_{N,m,\xi,\lambda}.
$
\par
For an abelian variety $A/K$ and a rational prime $\ell$, write
$V_\ell(A):=T_\ell(A)\otimes_{\Z_\ell}\Q_\ell$ for the covariant
Tate representation and
$W_\ell(A):=H^1_{\acute et}(A_{\overline K},\Q_\ell)=V_\ell(A)^\vee$
for its cohomological dual. If $E$ is a coefficient field and
$\lambda\mid\ell$ is a place of $E$, put
$V_{A,\lambda}:=V_\ell(A)\otimes_{\Q_\ell}E_\lambda$ and
$W_{A,\lambda}:=W_\ell(A)\otimes_{\Q_\ell}E_\lambda$.

When $A$ has real multiplication by $K_N$ and
$\mathfrak l\mid\ell$ is a coefficient place of $K_N$,
$V_{\mathfrak l}(A)$ denotes the corresponding rank-two
$K_{N,\mathfrak l}$-linear realization. At prime level, the prime
$\mathfrak p\mid p$ is unique. In the local $p$-adic discussion,
$V_p(A)$ denotes the covariant rational Tate representation, viewed
as a rank-two $K_{p,\mathfrak p}$-linear representation.

When applying Skinner--Wiles~\cite[Theorem~A, \S4.5]{SkinnerWiles},
we use $\DO_{N,m}(\xi)$ for the nearly ordinary condition that,
at the unique place above $p$ for $N=p^a$, the relevant
$K_{N,v}$-linear covariant RM realization admits a stable rank-one
quotient with all labelled Hodge--Tate weights equal to zero.
The main prime-level theorem does not assume this condition;
it derives it from the explicit deep-cusp hypothesis.

\paragraph{Additional notation.}
We write $\delta_{\mathfrak q}(\Pi)$ for the constant term of
the cohomological Hecke polynomial, with $\Pi$ suppressed when
fixed. Within Lemma~\ref{lem:det-rigidity},
$d_{\mathfrak q}$ is defined locally as the determinant correction
$\det V_\lambda^{(m)}(\Frob_{\mathfrak q})/
\eps_\lambda(\Frob_{\mathfrak q})$; that quantity is proved to be
$1$ and is distinct from the Hecke constant term.
For a quadratic extension $F/K$, $\delta_{F/K}:G_K\to\{\pm1\}$
denotes its characteristic-zero character, and $\bar\delta_{F/K}$
its reduction in odd residual characteristic. When $N=p^a$, we abbreviate these characters as $\delta_N$
and $\bar\delta_N$ for $(F,K)=(F_N,K_N)$. We write
$a_{\mathrm{HG}}=m/N$ for the classical hypergeometric parameter,
occasionally denoted by $a$ below, to distinguish it from
the exponent in $N=p^a$.

\subsection{Differential equation, trace field, and symmetry}
Let $N\ge3$ and $(m,N)=1$, with $m$ chosen as above, and put
$a=m/N$. For $|t|<1$, the classical hypergeometric function
\[
{}_2F_1(a,1-a;1;t)
 =\sum_{j\ge0}\frac{(a)_j(1-a)_j}{(j!)^2}t^j
\]
defines a germ at $t=0$. We consider its analytic continuations along paths in
$\mathbf P^1(\mathbf C)\setminus\{0,1,\infty\}$. Each branch satisfies
\begin{equation}\label{eq:hgde}
 t(1-t)y''+(1-2t)y'-a(1-a)y=0.
\end{equation}
The local exponents at $0$, $1$, and $\infty$, respectively, are
\[
(0,0),\qquad(0,0),\qquad(a,1-a).
\]
Thus the local monodromies at $0$ and $1$ are nontrivial unipotents,
and the semisimple part of the local monodromy at infinity has eigenvalues $\zeta_N^m,\zeta_N^{-m}$.  The trace field is
\[
K_N:=\Q(\zeta_N)^+.
\]
Equation~\eqref{eq:hgde} is invariant under $t\mapsto1-t$.

\begin{lemma}\label[lemma]{lem:involution}
Let $\iota:U\to U$ be the involution $t\mapsto1-t$.
Then pullback by $\iota$ preserves the geometric hypergeometric
local system associated with $HD_{N,m}$. After extending
coefficients if necessary, the corresponding arithmetic local
systems differ by a constant finite-order character of $G_{K_N}$.
Consequently, the associated covariant dual representations
at $t$ and $1-t$ differ by the inverse character twist.
In particular, the existence of a Galois-stable rank-one quotient
with all labelled Hodge--Tate weights zero is preserved under
$t\mapsto1-t$. Dualizing such a quotient gives a weight-zero
subrepresentation of the corresponding cohomological realization.
\end{lemma}

\begin{proof}
Put $z=1-t$ and $u(z)=y(1-z)$. Substitution into \eqref{eq:hgde}
gives the same differential equation and hence identifies the
corresponding absolutely irreducible geometric local systems.  Let $r$ and $r'$ denote the two arithmetic extensions on $\pi_1(U)$.  Since their restrictions to $\pi_1(U_{\overline K_N})$ are isomorphic and absolutely irreducible, Schur's lemma applied to the one-dimensional geometric intertwiner line gives a character
\[
\chi:G_{K_N}\longrightarrow \overline{E_\lambda}^{\times}
\qquad\text{with}\qquad r'\simeq \chi\otimes r,
\]
after enlarging the coefficient field $E_\lambda$ if necessary.
To justify the $p$-adic Hodge-theoretic assertions, choose one
rational point $\xi_0\in U(\Q)$ and specialize the generic
comparison there. The specialized representations satisfy
\[
r'_{\xi_0}\simeq \chi\otimes r_{\xi_0}.
\]
The character $\chi$ is unramified outside a finite set of places.
Indeed, both specialized arithmetic representations are unramified
outside finite sets of places, and they differ by the twist $\chi$.
Both arise from geometric realizations, are de Rham at places
above the coefficient characteristic, have the same labelled
Hodge--Tate multiset $\{0,1\}$, and are pure of the same weight.
Since both specialized representations are de Rham at places above
the coefficient characteristic, their Hom representation is also
de Rham. After extending coefficients if necessary, the character
$\chi$ occurs as a one-dimensional subrepresentation of
\[
\operatorname{Hom}_{E_\lambda}(r_{\xi_0},r'_{\xi_0}),
\]
and is therefore de Rham. At each embedding twisting by $\chi$ translates the
Hodge--Tate multiset by a weight $h$. Since
$\{0,1\}+h=\{0,1\}$, this weight is zero at every embedding.
Lemma~\ref{lem:rankonezero} therefore shows that $\chi$ has finite
order. On the covariant duals the twist is $\chi^{-1}$. It preserves
the labelled weights of every stable quotient, including the
rank-one quotient of weight zero. Dualizing that quotient gives
the weight-zero subrepresentation on the cohomological side.
Proposition~\ref{prop:prime-deep-DO} descends the covariant
filtration to the original coefficient field at the second cusp.
\end{proof}

\subsection{McCarthy's finite-field hypergeometric function and Frobenius traces}\label{subsec:finitefield}
Several normalizations of finite-field hypergeometric functions
appear in the literature. We use McCarthy's Gauss-sum normalization
\cite[Definition~1.4]{McCarthyFF} to compare directly with the
finite sums appearing in the motivic framework below.  Let $q$ be a prime power, let $\widehat{\mathbb F_q^\times}$ be the group of multiplicative characters of $\mathbb F_q^\times$, extend each such character to $\mathbb F_q$ by setting its value at $0$ equal to $0$, and let $\varepsilon$ denote the trivial character.  Fix a nontrivial additive character $\theta$ of $\mathbb F_q$ and define
\[
g(\chi):=\sum_{x\in\mathbb F_q}\chi(x)\theta(x).
\]
For multiplicative characters $A_0,\ldots,A_n,B_1,\ldots,B_n$ and $x\in\mathbb F_q$, McCarthy defines
\begin{align}
 &{}_{n+1}F_n^{\star}\!\left(
 \begin{matrix} A_0,&A_1,&\ldots,&A_n\\
                  &B_1,&\ldots,&B_n\end{matrix}
 \middle|x\right)_q \notag\\
 &\quad=\frac1{q-1}\sum_{\chi\in\widehat{\F_q^\times}}
 \left(\prod_{i=0}^n\frac{g(A_i\chi)}{g(A_i)}\right)
 \left(\prod_{j=1}^n
       \frac{g(\overline{B_j\chi})}{g(\overline{B_j})}\right)
 g(\bar\chi)\,\chi(-1)^{n+1}\chi(x).
 \label{eq:mccarthy-definition}
\end{align}
McCarthy proves that this expression is independent of the choice of additive character and gives its precise relation with Greene's finite-field hypergeometric function; see \cite[\S2]{McCarthyFF}.  Beukers--Cohen--Mellit subsequently note that their normalized Gauss-sum convention coincides with McCarthy's normalization \cite[Definition~1.1 and the discussion following it]{BCM}.

For our prime-level datum, let $p\ge5$, let $\mathfrak P\nmid p$ be a prime of $F_p=\Q(\zeta_p)$ with residue field $k_{\mathfrak P}$ of cardinality $q$, and let
\[
\chi_{\mathfrak P}:k_{\mathfrak P}^{\times}\longrightarrow \mu_p
\]
be the order-$p$ character characterized by
\[
\chi_{\mathfrak P}(x)\equiv x^{(q-1)/p}\pmod{\mathfrak P}.
\]
Put
\[
A_{\mathfrak P,m}:=\chi_{\mathfrak P}^{\,m}.
\]
For each specialization whose reduction satisfies
$\bar\xi\in k_{\mathfrak P}\setminus\{0,1\}$,
we define the finite-field hypergeometric function attached to
\[
HD_{p,m}=\left(\left\{\frac mp,1-\frac mp\right\};\{1,1\}\right)
\]
by
\begin{equation}\label{eq:mccarthy-ranktwo}
 \mathcal F_{\mathfrak P}(HD_{p,m};\xi)
 ={}_2F_1^{\star}\!\left(
 \begin{matrix}A_{\mathfrak P,m},&A_{\mathfrak P,m}^{-1}\\
                                &\eps\end{matrix}
 \middle|\bar\xi\right)_q.
\end{equation}

The motivic Frobenius-trace theorem of GPRV~\cite[Theorem~8.15]{GPRV}
is formulated in terms of a normalized finite hypergeometric sum $H_q$.
We specialize their definition to our rank-two datum and fix the
character generator to agree with \eqref{eq:mccarthy-ranktwo}.

\begin{definition}[The normalized GPRV sum in rank two]\label[definition]{def:GPRV-Hq}
Let $q=|k_{\mathfrak P}|$ with $p\mid(q-1)$, and choose a generator
$\omega$ of $\widehat{k_{\mathfrak P}^{\times}}$ satisfying
$\omega^{(q-1)/p}=\chi_{\mathfrak P}$.
For $r\in\mathbb Z$, put $g(r)=g(\omega^r)$ and set
$a=m(q-1)/p$ and $b=(p-m)(q-1)/p$. For
$t\in k_{\mathfrak P}^{\times}$, the specialized GPRV normalized
finite sum is
\begin{equation}\label{eq:GPRV-Hq-ranktwo}
H_q\!\left(\left(\frac mp,1-\frac mp\right),(1,1)\mid t\right)
:=\frac1{1-q}\sum_{r=0}^{q-2}
  \frac{g(r+a)g(r+b)g(-r)^2}{g(a)g(b)}\,\omega(t)^r.
\end{equation}
This is the specialization of GPRV's normalized Gauss-sum formula
\cite[(34)]{GPRV}. The convention agrees with their arithmetic
character choice after the reindexing in the proof below.
We use this formula at good $t=\bar\xi\notin\{0,1\}$.
\end{definition}

For our symmetric rank-two datum, the conventions of
McCarthy~\cite[Definition~1.4]{McCarthyFF} and
GPRV~\cite[equation~(34)]{GPRV}
agree without any additional normalization factor.

\begin{proposition}\label[proposition]{prop:mccarthy-gprv}
For the symmetric rank-two datum,
\[
 \mathcal F_{\mathfrak P}(HD_{p,m};\xi)
 =H_q\!\left(\left(\frac mp,1-\frac mp\right),(1,1)
             \mid\bar\xi\right),
\]
where $H_q$ is given explicitly by \eqref{eq:GPRV-Hq-ranktwo}.
\end{proposition}

\begin{proof}
Choose a generator $\omega$ of $\widehat{k_{\mathfrak P}^{\times}}$
whose $(q-1)/p$-th power is the fixed character
$\chi_{\mathfrak P}$.  Thus
$A_{\mathfrak P,m}=\omega^{m(q-1)/p}$.
Put $g(r):=g(\omega^r)$ for $r\in\mathbb Z$ and write
$\chi=\omega^r$ in McCarthy's definition.  Note that
McCarthy's $n=1$ in ${}_{n+1}F_n^\star$ refers to one lower
character, whereas the parameter $n=2$ in the GPRV formula
counts the two upper and two lower entries of this rank-two datum.
Here $B_1=\varepsilon$, $g(\varepsilon)=-1$, and $n=1$.
McCarthy's definition \eqref{eq:mccarthy-definition} therefore gives
\[
-\frac{1}{q-1}\sum_{r=0}^{q-2}
\frac{g\!\left(r+\frac{m(q-1)}p\right)
      g\!\left(r+\frac{(p-m)(q-1)}p\right)
      g(-r)^2}
     {g\!\left(\frac{m(q-1)}p\right)
      g\!\left(\frac{(p-m)(q-1)}p\right)}
\omega(\bar\xi)^r.
\]
On the other hand, substituting
$\boldsymbol\alpha=(m/p,1-m/p)$ and $\boldsymbol\beta=(1,1)$
into the GPRV definition \eqref{eq:GPRV-Hq-ranktwo} gives the same
expression.  Indeed, put $a=m(q-1)/p$ and
$b=(p-m)(q-1)/p$.  The product of the two GPRV Gauss-sum
factors at index $r$ is
\[
 \prod_{i=1}^{2}
 \frac{g\bigl(r+\alpha_i(q-1)\bigr)
       g\bigl(-r-(q-1)\bigr)}
      {g\bigl(\alpha_i(q-1)\bigr)g\bigl(-(q-1)\bigr)}
 =\frac{g(r+a)g(r+b)g(-r)^2}{g(a)g(b)g(0)^2}.
\]
Here $g(-r-(q-1))=g(-r)$ since
$\omega^{q-1}=1$, and $g(0)=g(\varepsilon)=-1$, so
$g(0)^2=1$.  Moreover, $(-1)^2=1$, hence the GPRV twist
is $\omega(\bar\xi)^r$, and its prefactor satisfies
$1/(1-q)=-1/(q-1)$.
The arithmetic generator of \cite[Definition~6.3]{GPRV} has
$(q-1)/p$-th power $\chi_{\mathfrak P}^{-1}$. Write it as
$\omega^j$, where $j$ is a unit modulo $q-1$ and
$j\equiv-1\pmod p$. Reindex its Gauss-sum formula by
$r'\equiv jr\pmod{q-1}$. Multiplication by $j$ interchanges $a$
and $b$ modulo $q-1$ and fixes the lower exponents, which are zero
modulo $q-1$. The sums therefore agree term by term after reindexing.
\end{proof}

\begin{lemma}\label[lemma]{lem:mccarthy-euler}
Let $k=\F_q$ and let $A$ be a nontrivial multiplicative character
of $k^\times$, extended to $k$ by $A(0)=0$.  For $t\in k^\times$ set
\[
 S_A(t):=\sum_{x\in k}A(x)A^{-1}(1-x)A(1-tx).
\]
Then, with the same additive-character and Gauss-sum convention
as in \eqref{eq:mccarthy-definition},
\[
 {}_2F_1^{\star}\!\left(
   \begin{matrix} A,&A^{-1}\\ &\eps\end{matrix}
   \middle|t\right)_q
 =-A(-1)\,S_A(t).
\]
In particular, the identity applies to
$A=\chi_{\mathfrak P}^{\,m}$ and every good specialization
$t=\bar\xi$ used above.
\end{lemma}

The same identity follows from \cite[Proposition~2.5]{McCarthyFF}
and \cite[Definition~3.5]{Greene} by taking the upper characters
in the order $A^{-1},A$ and using $\binom{A}{\varepsilon}=-1/q$
in Greene's convention. The following proof computes the scalar
directly in the Gauss-sum normalization used here.

\begin{proof}
For a multiplicative character $\chi$ of $k^\times$, substitute
$u=tx$ in the
multiplicative Fourier coefficient of $S_A$ to obtain
\[
 \sum_{t\in k^\times} S_A(t)\chi^{-1}(t)
   = J(\chi^{-1},A)\,J(A\chi,A^{-1}),
 \qquad J(B,C)=\sum_{u\in k} B(u)C(1-u).
\]
The term $x=0$ contributes zero. Since the second character in
each Jacobi sum is nontrivial, the Gauss--Jacobi identities
\cite[Chapter~1]{BerndtEvansWilliams} give
\[
 J(B,C)=
 \frac{g(B)g(C)g((BC)^{-1})}{q\,(BC)(-1)}.
\]
For $BC\ne\eps$ this follows by expanding $g(B)g(C)$ and
using $g(BC)g((BC)^{-1})=q\,(BC)(-1)$. For $BC=\eps$, it
follows from $J(C^{-1},C)=-C(-1)$ and $g(\eps)=-1$.
Applying the formula to both Jacobi sums gives
$g(A\chi)g(A^{-1}\chi)g(\chi^{-1})^2/q$, because
$g(A)g(A^{-1})=qA(-1)$.
Fourier inversion and \eqref{eq:mccarthy-definition} therefore give,
for $t\in k^\times$,
\[
 {}_2F_1^{\star}\!\left(
   \begin{matrix} A,&A^{-1}\\ &\eps\end{matrix}
   \middle|t\right)_q
 =-A(-1)\,S_A(t).
\]
This calculation includes the trivial Fourier character
and the character for which $A\chi^{-1}=\eps$.
\end{proof}

We write $\mathcal F_{\mathfrak P}(HD_{p,m};\xi)$ for the
McCarthy value in \eqref{eq:mccarthy-ranktwo}. For the effective
Euler realization fixed in Definition~\ref{def:effective-normalization},
the direct comparison proved in Proposition~\ref{prop:GPRVinputs}(v)
gives
\begin{equation}\label{eq:finite-trace-basic}
 \mathcal F_{\mathfrak P}(HD_{p,m};\xi)
 =\operatorname{tr}\!\left(
 \rho^{\eff}_{p,m,\xi,\lambda}(\Frob_{\mathfrak P})\right)
\end{equation}
at every prime $\mathfrak P$ of $F_p$ such that
$\mathfrak P\nmid p\ell$ and
$v_{\mathfrak P}(\xi)=v_{\mathfrak P}(1-\xi)=0$,
where $\lambda\mid\ell$. Here $\Frob_{\mathfrak P}$ is geometric
Galois Frobenius. On the good special fibre, the $q$-power
Frobenius morphism acts on points by the arithmetic Frobenius
permutation. Its pullback on cohomology acts as geometric
Galois Frobenius, by \cite[Propositions~29.10 and~29.12 and
Remark~29.11, pp.~167--168]{MilneLEC}. If a good prime has residue characteristic $\ell$, one can
choose a different coefficient prime in the compatible system to apply
\eqref{eq:finite-trace-basic}.

\subsection{The GPRV realization and exact inputs}
For the parameters
\[
(a,b)=\left(\frac mN,1-\frac mN\right),\qquad(c,d)=(1,1),
\]
the datum is generic.  GPRV's condition $(\mathbf{Irr})$ for the Euler
curve is verified separately by the denominator calculation
\[
d-b=\frac mN,\qquad b-c=-\frac mN,\qquad a-d=-\frac{N-m}{N}.
\]
Since $(m,N)=1$, none of these differences is integral, and each has exact denominator $N$.  Thus the least common multiple of their denominators is $N$, which verifies $(\mathbf{Irr})$ by \cite[Definition~8.4 and Lemma~8.5]{GPRV}.  Separately, genericity gives absolute irreducibility of the geometric hypergeometric representation by \cite[Proposition~3.9]{GPRV}, so the rank-two rigidity statement applies.  The stabilizer $H$ of the two parameter multisets contains $-1$, and its fixed field is $K_N$ for the symmetric datum.

We now fix the Euler realization and the cohomological
conventions used in our application of the results
of Golfieri Madriaga, Pacetti, and
Rodriguez-Villegas~\cite{GPRV}.

\begin{definition}[The effective Euler realization and cohomological conventions]\label[definition]{def:effective-normalization}
Let $U=\mathbf P^1_{K_N}\setminus\{0,1,\infty\}$. Over $U$ use
the smooth proper Euler family obtained by completing the cyclic
cover \cite[Definition~8.2]{GPRV}
\[
 C_{N,m}(t):\quad y^N=x^m(1-x)^{N-m}(1-tx)^m.
\]
Fix a finite extension $L/E_\lambda$ and a coefficient embedding
$F_N\hookrightarrow L$. Over $F_N$, consider the rank-two summand of
$H^1$ with coefficients in $L$ defined as
the image of the idempotent projector
\[
e_{\chi_0}=\frac{1}{N}\sum_{\zeta\in\mu_N}
\chi_0(\zeta)^{-1}s_\zeta^*,
\qquad s_\zeta(x,y)=(x,\zeta y),
\qquad \chi_0(\zeta)=\zeta
\]
through the chosen embedding.
 The exponent $m$ is already in
the Euler equation. The projector uses the tautological
character $\chi_0$.

For descent to $K_N$, choose the representatives
$(m/N,-m/N;0,0)$ of $(m/N,1-m/N;1,1)$ modulo integers. The
exponents in \cite[Definition~8.2 and Remark~8.3]{GPRV} are
$(m,N-m,N+m,-N)$, which differ from those of the displayed model
by $(0,0,N,-N)$. The coordinate for these representatives is
$y_{\mathrm{s}}=y(1-tx)/t$, a deck-equivariant rescaling.
In the Kummer coordinate $w=y/(1-x)$ the cover is
$w^N=(x(1-tx)/(1-x))^m$, and the involution of
\cite[Theorem~9.2 and Proposition~9.5, equation~(73)]{GPRV}
is $(x,w)\mapsto(1/(tx),1/w)$. Indeed the rational function
$x(1-tx)/(1-x)$ is inverted by $x\mapsto1/(tx)$.
The involution conjugates $s_\zeta$ to $s_{\zeta^{-1}}$.
The nontrivial element of $\Gal(F_N/K_N)$ also exchanges
the two characters, so the raw $\chi_0$-summand alone is
only defined over $F_N$. Taking pullback from the quotient identifies
its labelled rank-two cohomology, by projection with $e_{\chi_0}$,
with the fixed Euler summand over $F_N$. Equivalently, over
$F_N$ the invariants of the involution on the pair of summands
project isomorphically onto the first summand. We fix this
quotient and its real-cyclotomic coefficient label on $U$
before taking any fibre. Write $\rho^{\mathrm{raw}}_{N,m,\lambda}$
for the resulting lisse representation on $U$.

Let $\kappa_N$ be the restriction to $G_{K_N}$ of a fixed
Dirichlet extension, as in \cite[Corollary~8.10 and Lemma~9.4]{GPRV},
of the character of $F_{2N}/F_N$ in
\cite[Definition~8.8]{GPRV}. On $G_{K_N}$ it has order dividing
two and is unramified away from $2N$. For odd $N$, we take it
to be trivial because $F_{2N}=F_N$. The effective realization
$\rho^{\eff}_{N,m,\xi,\lambda}$ is the fibre at $\xi$ of the
chosen raw family twisted by the single constant character
$\kappa_N^m$. This is the Euler realization underlying
\cite[Definition~8.11, equation~(67)]{GPRV} with its scalar
fixed by the direct trace calculation below. Its labelled
Hodge--Tate weights are $\{0,1\}$ by \cite[\S10.1]{GPRV}.

We write $\Frob_{\mathfrak q}$ for geometric Frobenius and use
the Hodge--Tate convention in which the cyclotomic character
$\eps_\lambda$ has weight $-1$.  A cohomological RM factor $W$
has labelled weights $\{0,1\}$ and geometric-Frobenius weight $1$;
its covariant dual $V=W^\vee$ has labelled weights $\{-1,0\}$ and
geometric-Frobenius weight $-1$.  Thus, at a good prime of norm $Q$,
their geometric-Frobenius eigenvalues have absolute values
$Q^{1/2}$ and $Q^{-1/2}$, respectively. If arithmetic
Frobenius acts on $V$ by $M$, geometric Frobenius acts on
$W$ by $M^{\mathsf T}$, by contragredient duality.
Consequently, these actions have the same trace and
characteristic polynomial, without an additional Tate twist
\cite[Remark~29.11]{MilneLEC}.

For an abelian variety of dimension $g$, a polarization gives
\[
 \det V_{A,\lambda}=\eps_\lambda^g,
 \qquad \det W_{A,\lambda}=\eps_\lambda^{-g}.
\]
For a two-dimensional RM factor we initially write
\[
 \det V^{(m)}=\psi\eps_\lambda,
 \qquad \det W^{(m)}=\psi^{-1}\eps_\lambda^{-1},
\]
with $\psi$ finite order.  The finite-order assertion follows from the weights and
Lemma~\ref{lem:rankonezero}.  The exact identity $\psi=1$ for
the prime-level plus family is proved in
\Cref{lem:det-rigidity,lem:RMtorsion}.

We compare the GPRV realization~\cite[Theorem~8.20]{GPRV} with $W^{(m)}$ and apply
Skinner--Wiles~\cite[Theorem~A, \S4.5]{SkinnerWiles} to $V^{(m)}$.  These are dual representations, and the duality is
kept separate from the finite-order arithmetic comparison.
\end{definition}

For an abelian variety $A/K$ of dimension $g$, the polarization pairing on
the full covariant Tate module has multiplier $\eps_\lambda$.  The
displayed determinants therefore concern the full $2g$-dimensional
representations.  On a two-dimensional real-multiplication factor the
determinant exponent is one, with a possible finite-order character
that must be checked on the chosen arithmetic family.
Lemmas~\ref{lem:det-rigidity} and \ref{lem:RMtorsion} carry out that
check for the untwisted plus Jacobian.

The ordinary toric--lattice quotient~\cite[Expos\'e~IX, \S5]{SGA7I} is constructed on $V^{(m)}$,
whereas the finite-field trace belongs to $W^{(m)}$.  We therefore
dualize before making the automorphic character twist.  At a good
prime of norm $Q$, duality changes the absolute values of the Frobenius
roots from $Q^{-1/2}$ to $Q^{1/2}$ and inverts the determinant.

\begin{remark}[Automorphic normalization dictionary]\label[remark]{rem:automorphic-dictionary}
To distinguish the covariant Tate-module convention from the
cohomological convention used for GPRV, we use the following
dictionary throughout.  If $\pi$ is a parallel-weight-two cuspidal automorphic representation over a totally real field, write $r^{\mathrm{coh}}_{\pi,\lambda}$ for its two-dimensional Galois representation in the geometric-Frobenius cohomological normalization used in this paper.  Thus an RM cohomological factor is compared with $r^{\mathrm{coh}}_{\pi,\lambda}$.  Its covariant Tate dual is
$
(r^{\mathrm{coh}}_{\pi,\lambda})^\vee.
$
Accordingly, when the theorem of Skinner--Wiles~\cite[Theorem~A, \S4.5]{SkinnerWiles}
is applied to a covariant Tate factor $V$, the statement that $V$ is automorphic means that there is a parallel-weight-two $\pi$ for which
\[
V\simeq (r^{\mathrm{coh}}_{\pi,\lambda})^\vee;
\]
dualizing then gives the cohomological identification
\[
W=V^\vee\simeq r^{\mathrm{coh}}_{\pi,\lambda}.
\]
No Tate twist is hidden in this passage.  At an unramified place, duality simply inverts the two geometric-Frobenius eigenvalues, and determinants are inverted accordingly.  In particular, a covariant determinant $\psi\eps_\lambda$ corresponds to cohomological determinant $\psi^{-1}\eps_\lambda^{-1}$.  Every later use of ``automorphic'' for $V$ or $W$ is interpreted through this dictionary.

For finite-order characters we use geometric reciprocity.  Thus a
Galois character $\nu$ corresponds to the Hecke character $\eta$
specified, at every unramified finite place, by
\[
 \eta(\varpi_{\mathfrak q})
 =\nu(\Frob_{\mathfrak q}^{\mathrm{geom}}),
\]
where $\varpi_{\mathfrak q}$ is a local uniformizer.  
In this convention,
\[
r^{\mathrm{coh}}_{\pi\otimes\eta,\lambda}
\simeq
\nu_\lambda\otimes r^{\mathrm{coh}}_{\pi,\lambda}.
\]
Using the opposite reciprocity convention replaces
the corresponding Hecke character by its inverse.
\end{remark}

We use the following consequences of \cite{GPRV}.
\begin{proposition}\label[proposition]{prop:GPRVinputs}
For every $\xi\in U(K_N)$, there is an effective,
semisimple, rank-two compatible system
\[
 \rho^{\eff}_{N,m,\xi,\lambda}:
 G_{K_N}\longrightarrow\mathrm{GL}_2(E_\lambda)
\]
with the following properties.
\begin{enumerate}[label=(\roman*)]
\item The motive is defined over $K_N$, and the coefficient field
of a specialization in $K_N$ is contained in $K_N$
\cite[Theorem~9.2]{GPRV}.  
\item The generic geometric restriction is the classical
hypergeometric monodromy representation
\cite[Theorem~8.20]{GPRV}.
\item It is pure of weight one and has labelled Hodge--Tate
weights $\{0,1\}$ at every embedding \cite[\S10.1]{GPRV}.
\item Every nonsingular characteristic-zero specialization is
irreducible over its stated coefficient field
\cite[Theorem~10.1]{GPRV}.
\item Let $\lambda\mid\ell$ and let $\mathfrak P$ be a prime of
$F_N$ with $\mathfrak P\nmid N\ell$ and
$v_{\mathfrak P}(\xi)=v_{\mathfrak P}(1-\xi)=0$.
The restriction to $G_{F_N}$ is unramified at $\mathfrak P$, and
the trace of its geometric Frobenius is the normalized finite
hypergeometric sum of \cite[Theorem~8.15]{GPRV}.
The reduction of $\zeta_N$ has exact order $N$, so
$N\mid(\#k_{\mathfrak P}-1)$.
\end{enumerate}
Its determinant is a finite-order character times
$\eps_\lambda^{-1}$.
\end{proposition}

\begin{proof}
For (iv), we use the irreducibility argument of
\cite[Theorem~10.1]{GPRV}. A rank-one
subrepresentation over the totally real base
would be a finite-order character times an
integral power of the cyclotomic character.
This contradicts the weight-one purity of
the corresponding Euler cohomology.
For the prime-level representation,
\Cref{lem:prime-absolute-irred} gives the
argument after any finite extension of the
coefficient field. Irreducibility also
implies semisimplicity.

For the determinant, put
\[
\delta_\lambda:=\det\rho^{\eff}_{N,m,\xi,\lambda}\,\eps_\lambda.
\]
By the Hodge--Tate weights \(\{0,1\}\), purity of weight one, and finite ramification, \(\delta_\lambda\) is a finitely ramified rank-one de Rham character with every labelled Hodge--Tate weight equal to zero and Frobenius weight zero.  The rank-one character argument recorded in Lemma~\ref{lem:rankonezero} below therefore shows that \(\delta_\lambda\) is finite order after enlarging the coefficient field if necessary.  Hence
\[
\det\rho^{\eff}_{N,m,\xi,\lambda}=\psi_\lambda\eps_\lambda^{-1}
\]
with \(\psi_\lambda\) finite order. 

Part (i) follows from \cite[Theorem~9.2]{GPRV},
which gives the descent to $K_N$ and the
coefficient-field statement. Part (ii) follows
from \cite[Theorem~8.20]{GPRV}, which identifies
the geometric monodromy with the classical
hypergeometric representation. The purity
and Hodge--Tate weights in (iii) follow from
\cite[\S10.1]{GPRV}.
A constant finite-order twist does not change
the geometric representation, purity of
weight one, or the labelled Hodge--Tate weights.

For (v), set $k=k_{\mathfrak P}$, $q=\#k$ and
$A=\chi_{\mathfrak P}^{\,m}$ with the power-residue convention
used in \eqref{eq:mccarthy-ranktwo}. Write $t=\bar\xi$.
The branch points $0$, $1$, $1/t$, and $\infty$ are distinct,
and the cyclic cover has tame degree at $\mathfrak P$, giving the smooth
proper good-reduction model of \cite[Remark~7.1 and Theorem~7.4]{GPRV}.
Smooth proper base change away from $\ell$ is equivariant for
the deck action and identifies the fixed characteristic-zero
projector with the one on the good reduction. This establishes
unramifiedness of the raw cyclotomic summand while preserving
its coefficient label. The twist is also unramified: for odd $N$ it is
trivial, and for even $N$ the condition $\mathfrak P\nmid N$
implies $\mathfrak P\nmid 2N$.

For clarity, the projector sign in the trace calculation can
be seen directly. Write $f_t(x)=x^m(1-x)^{N-m}(1-tx)^m$.
Apply the Lefschetz trace formula to the $q$-power Frobenius
morphism composed with $s_\zeta$, and average with weights
$\chi_0(\zeta)^{-1}/N$. Above an unbranched $k$-point $x$,
the fixed-point condition is $y=\zeta y^q$.
All $N$ points of that fibre are fixed exactly for
$\zeta^{-1}=f_t(x)^{(q-1)/N}$ in the residue field. Their
weighted contribution is $\chi_{\mathfrak P}(f_t(x))$.
The single point over each branch point gives zero after
averaging. The projector also kills $H^0$ and $H^2$.
Thus, in the geometric Frobenius convention of
\eqref{eq:finite-trace-basic}, the raw $H^1$ trace is
\[
 -\sum_{x\in k}\chi_{\mathfrak P}(f_t(x))=-S_A(t).
\]
The scalar from $\kappa_N^m$ is $A(-1)$ by
\cite[Lemma~8.9]{GPRV} when $N$ is even. For odd $N$ both
scalars are $1$, also in residue characteristic two.
The effective trace is therefore $-A(-1)S_A(t)$.
By the direct Euler-sum identity in
Lemma~\ref{lem:mccarthy-euler}, this is exactly the
McCarthy ${}_2F_1^\star$ value for $A=\chi_{\mathfrak P}^m$.
Proposition~\ref{prop:mccarthy-gprv} identifies that McCarthy
value with the normalized GPRV finite sum for prime denominator;
the same termwise Gauss-sum comparison, with $p$ replaced by
$N$ and $\gcd(m,N)=1$, gives the identification here.
Thus the use of the Euler sum in this Frobenius-trace
normalization is explicit and independent of the printed
Jacobi-motive sign discussed next.

In the specified version of GPRV~\cite[equations~(26) and~(67)
and Lemma~9.3]{GPRV}, the printed Jacobi-motive factor exhibits
a sign discrepancy for this datum. The formal
parameter in equation~(67) reduces to $2\langle0\rangle$.
With $g(0)=-1$, the literal equation~(26) then gives $-1$,
whereas Lemma~9.3 gives $+1$. The fixed-projector trace
calculation above determines the normalization directly.

\end{proof}

\begin{lemma}\label[lemma]{lem:automorphic-duality}
Under the convention of Remark~\ref{rem:automorphic-dictionary},
if $V\simeq(r^{\mathrm{coh}}_{\pi,\lambda})^\vee$, then
$V^\vee\simeq r^{\mathrm{coh}}_{\pi,\lambda}$, with no Tate twist.
\end{lemma}

\begin{proof}
	Taking duals on both sides of the given isomorphism,
	we obtain
	\[
	V^\vee \simeq
	\bigl((r^{\mathrm{coh}}_{\pi,\lambda})^\vee\bigr)^\vee
	\simeq r^{\mathrm{coh}}_{\pi,\lambda}.
	\]
	The second isomorphism follows from the natural
	identification of a finite-dimensional representation
	with its double dual. This agrees with the covariant
	Tate-module convention used in our application of
	Skinner--Wiles
	\cite[Theorem~A, \S4.5]{SkinnerWiles}.
\end{proof}
	
\begin{lemma}\label[lemma]{lem:rankonezero}
Let $F$ be totally real, let $L/\Q_\ell$ be finite, and let
$\chi:G_F\to L^\times$ be continuous, finitely ramified, and
de Rham at every place above $\ell$.  If every labelled
Hodge--Tate weight is zero, then $\chi$ has finite image.
After a finite coefficient extension, it is the $\ell$-adic
realization of a finite-order algebraic Hecke character of $F$.
\end{lemma}

\begin{proof}
	First suppose that $v\mid\ell$. Since $\chi$ is
	de Rham, its restriction to $G_{F_v}$ is
	locally algebraic by Tate's criterion
	\cite[Chapter~III, \S1.2, p.~III-7]{SerreAbelian}.
	The algebraic exponents of the corresponding
	character of $F_v^\times$ are its labelled
	Hodge--Tate weights
	\cite[Chapter~III, \S1.1, Proposition~2]{SerreAbelian}.
	Since all these weights are zero, the character
	is trivial on an open subgroup of
	$\mathcal O_{F_v}^\times$. By local class field
	theory, its restriction to inertia therefore
	has finite image.
	
	Now suppose that $v\nmid\ell$, and let $r$ be
	the residue characteristic at $v$.
	The group $\mathcal O_{F_v}^\times$ contains
	an open pro-$r$ subgroup, while
	$\mathcal O_L^\times$ contains an open
	pro-$\ell$ subgroup. By continuity, we may
	choose an open pro-$r$ subgroup of
	$\mathcal O_{F_v}^\times$ whose image under
	the local character lies in a pro-$\ell$
	subgroup of $\mathcal O_L^\times$.
	This image is both pro-$r$ and pro-$\ell$,
	and is therefore trivial. Thus $\chi$ has
	finite inertia image at $v$ as well.
	
	Since $\chi$ is ramified at only finitely
	many places, we may choose a modulus
	$\mathfrak m$, including the real places
	when necessary, such that $\chi$ is trivial
	on the local unit subgroups defining
	$\mathfrak m$
	(see \cite[Chapter~III, \S2.2,
	Propositions~1--2, pp.~III-10--III-11]
	{SerreAbelian}).
	By global class field theory, $\chi$ factors
	through the ray class group modulo
	$\mathfrak m$. This group is finite, so
	$\chi$ has finite order. Global reciprocity
	then identifies $\chi$ with the
	$\ell$-adic realization of a finite-order
	algebraic Hecke character.
\end{proof}

\section{Proofs of the main results}\label{sec:proofs}
We follow the four stages outlined in the introduction, keeping
track of the normalization, coefficient-labelled arithmetic comparison,
and hypotheses needed for modularity lifting.

\subsection{Arithmetic comparison with real-multiplication Jacobians}\label{sec:RM}

The geometric monodromy determines a rigid rank-two local system, but it
does not, by itself, determine its arithmetic extension.  We make this distinction explicit: first we identify the relevant
coefficient embedding of Darmon's real-multiplication action, and then
we account for the remaining arithmetic ambiguity by a finite-order
character.  The
comparison is made on the generic arithmetic fundamental group before
specializing to rational parameters.
\subsubsection{Rigid monodromy and the labelled RM realization}
Put
\[
\tau_{N,m}=\zeta_N^m+\zeta_N^{-m}\in\OK_{K_N}
\]
and, for each $(m,N)=1$, define
\begin{equation}\label{eq:integraltriple}
 U_0^{(m)}=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 U_1^{(m)}=\begin{pmatrix}1&0\\\tau_{N,m}-2&1\end{pmatrix},\qquad
 U_\infty^{(m)}=(U_0^{(m)}U_1^{(m)})^{-1}.
\end{equation}
We refer to $U^{(1)}$ as the \emph{base triple}.

\begin{lemma}\label[lemma]{lem:admissibletriple}
For $(m,N)=1$, the triple $U^{(m)}$ is admissible in the sense of
\cite[Definition~2.3]{DarmonFibres}.  Its monodromy at infinity has
exact order $N$, and its local conjugacy classes are those of
$HD_{N,m}$.  If $\iota_m:K_N\hookrightarrow E$ sends
$\tau_{N,1}$ to $\tau_{N,m}$, then
\[
 \iota_m(U_j^{(1)})=U_j^{(m)},\qquad j=0,1,\infty.
\]
\end{lemma}

\begin{proof}
All three matrices lie in $\mathrm{SL}_2(\OK_{K_N})$ and satisfy $U_0^{(m)}U_1^{(m)}U_\infty^{(m)}=1$.  The first two are nontrivial unipotents. Since
\[
\operatorname{tr}(U_0^{(m)}U_1^{(m)})=\tau_{N,m},\qquad \det(U_0^{(m)}U_1^{(m)})=1,
\]
the eigenvalues of $U_\infty^{(m)}$ are the distinct primitive
$N$-th roots $\zeta_N^m$ and $\zeta_N^{-m}$. Thus $U_\infty^{(m)}$
has order $N$. Finally, $U_0^{(m)}$ and $U_1^{(m)}$ have distinct fixed lines $\langle e_1\rangle$ and $\langle e_2\rangle$ because $\tau_{N,m}\ne2$ in characteristic zero.  Hence there is no common invariant line even after extension to an algebraic closure, so the generated representation is absolutely irreducible.  \cite[Proposition~3.12]{GPRV} gives the same three local conjugacy classes for the hypergeometric monodromy: the two finite local monodromies are nontrivial unipotents and the third has semisimple eigenvalues $\zeta_N^{m},\zeta_N^{-m}$.  Genericity ensures absolute irreducibility on the GPRV side by
\cite[Proposition~3.9]{GPRV}; the separate $(\mathbf{Irr})$ check above concerns the Euler curve.  
Both representations are absolutely irreducible and have the same local monodromy conjugacy classes. 
Hence, by rigidity (see \cite[Remark~3.8]{GPRV}),
the two geometric representations are isomorphic.
Finally, applying $\iota_m$ to the entries of
$U_j^{(1)}$ gives $U_j^{(m)}$ for
$j=0,1,\infty$, since
$\iota_m(\tau_{N,1})=\tau_{N,m}$.
\end{proof}

Let $A_N/U$ be a Darmon hypergeometric abelian scheme with
multiplication by $K_N$, obtained from the base triple by
\cite[Proposition~3.2]{DarmonFibres}.  At prime level we fix the
arithmetic family explicitly:
\begin{equation}\label{eq:pluscurve}
 \begin{split}
 A_p(t)&=\operatorname{Jac}(C_p^+(t)),\\
 C_p^+(t):\quad y^2&=(x+2)\bigl(f(x)+2-4t\bigr),
 \qquad f(x)=xg(x^2-2),
 \end{split}
\end{equation}
where $g$ is the characteristic polynomial of
$-(\zeta_p+\zeta_p^{-1})$.  For the Dickson-polynomial
background, see~\cite[Chapter~1]{LidlMullenTurnwald}.
This is the untwisted plus family studied by
Tautz--Top--Verberkmoes and Darmon
\cite{DarmonRigid,TTV}; see also Example~3 preceding
\cite[Proposition~3.4]{DarmonFibres}.  We label its $K_p$-action
so that the trace of the base monodromy at infinity is
$\tau_{p,1}$.  All torsion and reduction arguments below refer to
this explicit Jacobian. 
The geometric isomorphism does not necessarily give
an isomorphism of the arithmetic representations.
Since the geometric representations are absolutely
irreducible, the two arithmetic representations
differ by a character of $G_{K_N}$. We study
this character below.

\begin{lemma}\label[lemma]{lem:RM-coefficient-labels}
Let $g=[K_N:\Q]$ and let $L/\Q_\ell$ contain the images of all
embeddings of $K_N$.  Then
\[
 K_N\otimes_\Q L\simeq\prod_{\sigma:K_N\hookrightarrow L}L,
 \qquad
 V_\ell(A_N)\otimes_{\Q_\ell}L
 =\bigoplus_\sigma V_{\sigma,\ell},
\]
where each $V_{\sigma,\ell}$ has $L$-dimension two. The coefficient idempotents commute with the Galois
action, and the resulting decomposition is preserved under specialization of the family at $t=\xi$. The summand labelled by $\iota_m(\tau_{N,1})=\tau_{N,m}$ is the factor used in
Theorem~\ref{thm:RMgeneral}.

When $N=p$ and $\ell=p$, one has
$K_p\otimes_\Q\Q_p=K_{p,\mathfrak p}$, a field, and
$V_p(A_p)$ is rank two over it.  The $m$-label at $p$ is the scalar
conjugate
\[
 V_p(A_p)\otimes_{K_{p,\mathfrak p},\sigma_m}K_{p,\mathfrak p},
 \qquad \sigma_m(\tau_{p,1})=\tau_{p,m}.
\]
\end{lemma}

\begin{proof}
	The extension $K_N/\Q$ is separable, and $L$
	contains the images of all its embeddings.
	Hence
	\[
	K_N\otimes_\Q L
	\simeq \prod_{\sigma:K_N\hookrightarrow L}L.
	\]
	Let $e_\sigma$ be the corresponding idempotents.
	Since the real multiplication is defined over
	the base field, these idempotents commute with
	the Galois action. Thus
	\[
	V_{\sigma,\ell}
	=e_\sigma\bigl(V_\ell(A_N)
	\otimes_{\Q_\ell}L\bigr)
	\]
	is a Galois-stable summand.
	
	Since $\dim A_N=[K_N:\Q]=g$,
	the Tate module is free of rank two over
	$K_N\otimes_\Q\Q_\ell$. Hence each
	$V_{\sigma,\ell}$ has dimension two over $L$.
	The real-multiplication endomorphisms act
	on every nonsingular fibre, so this
	decomposition is preserved under
	specialization. The summand corresponding
	to $m$ is determined by
	\[
	\iota_m(\tau_{N,1})=\tau_{N,m}.
	\]
	
	Now suppose that $N=p$ and $\ell=p$.
	The prime $p$ is totally ramified in $K_p$,
	so
	\[
	K_p\otimes_\Q\Q_p=K_{p,\mathfrak p}
	\]
	is a field. Since $\mathfrak p$ is the unique
	prime above $p$, the automorphism $\sigma_m$
	acts on $K_{p,\mathfrak p}$. The $m$-labelled
	representation is obtained by scalar
	conjugation through $\sigma_m$, as in
	\Cref{lem:DO-m-independence}.
	This construction does not require reducing
	the characteristic-zero idempotents
	modulo $\mathfrak p$.
\end{proof}

\begin{theorem}\label{thm:RMgeneral}
	Let
	$
	U=\mathbf P^1_{K_N}\setminus\{0,1,\infty\},
	$
	and let $A_N/U$ be the Darmon hypergeometric
	abelian scheme. When $N=p$,
	we use the untwisted model \eqref{eq:pluscurve}.
	Let $E$ be a field containing the GPRV
	coefficient field and the images of $K_N$.
	For each coefficient prime $\lambda$ of $E$,
	let $V^{(m)}_{A_N,\lambda}$ be the
	two-dimensional covariant factor corresponding
	to the embedding $\iota_m$ determined by
	$
	\iota_m(\tau_{N,1})=\tau_{N,m}.
	$
	Write
	$
	W^{(m)}_{A_N,\lambda}
	=(V^{(m)}_{A_N,\lambda})^\vee.
	$
	Fix a coefficient prime $\lambda_0$ of $E$.
	Then, after a finite extension of
	$E_{\lambda_0}$, there exists a finite-order
	algebraic character
	$
	\nu^{(\lambda_0)}:
	G_{K_N}\longrightarrow\overline{\Q}^{\times}
	$
	such that
	$
	\rho^{\eff}_{N,m,\xi,\lambda_0}
	\simeq
	\nu^{(\lambda_0)}_{\lambda_0}
	\otimes
	W^{(m)}_{A_N(\xi),\lambda_0}
	$
	for every $\xi\in U(\Q)$.
	The same character $\nu^{(\lambda_0)}$
	works for every $\xi\in U(\Q)$.
\end{theorem}

\begin{proof}
We compare the generic families in five steps.

\smallskip
\noindent\emph{Step 1.}
Apply \Cref{lem:RM-coefficient-labels} with $L$ a finite extension of
$E_{\lambda_0}$ containing the fixed coefficient image of $F_N$.
Its primitive idempotent $e_{\iota_m}$ selects
$V^{(m)}_{A_N,\lambda_0}=e_{\iota_m}(V_\ell(A_N)\otimes L)$;
its dual is $W^{(m)}_{A_N,\lambda_0}$.  This fixes the $m$-label
\emph{before} comparing local systems or specializing.  
In particular, at the ramified prime $p$,
the ordinary quotient considered later is
obtained from the rank-two
$K_{p,\mathfrak p}$-linear representation
and its scalar conjugate. No decomposition
of the integral $\mathfrak p$-torsion
module is used. A further finite extension of $L$ suffices to define
the geometric intertwiner. Absolute irreducibility at prime level
follows from \Cref{lem:prime-absolute-irred}.

\smallskip
\noindent\emph{Step 2.}
By Lemma~\ref{lem:admissibletriple}, the triple
$U^{(1)}$ satisfies Darmon's admissibility
conditions. Since $U_1^{(1)}$ is unipotent,
\cite[Proposition~3.2]{DarmonFibres} applies.
We use the corresponding abelian scheme
$A_N/U$ introduced above. When $N=p$,
we take the untwisted Jacobian family
given in \eqref{eq:pluscurve}. Darmon's \cite[Proposition~3.4]{DarmonFibres} then identifies the geometric restriction of the factor obtained through a coefficient map $\phi:K_N\to E_{\lambda_0}$ with the rigid local system obtained by applying $\phi$ to the base triple.  Taking $\phi=\iota_m$ and using
$
\iota_m(U_j^{(1)})=U_j^{(m)}
$
from Lemma~\ref{lem:admissibletriple}, the $\iota_m$-Tate factor is therefore the rigid local system attached to $HD_{N,m}$. Since the idempotent is defined on the generic
family, the coefficient label $m$ remains
unchanged under specialization. On the Darmon side, $A_N$ is constructed from $m=1$ and
the index $m$ is introduced through $\iota_m$. Its dual has the
dual local system. 
Since the geometric monodromy has determinant
one and the representation has dimension two,
its dual is isomorphic to the original
representation over the geometric fundamental
group.

On the Euler side take the arithmetic family fixed in
Definition~\ref{def:effective-normalization}, using the same
coefficient embedding as in the Frobenius-trace comparison.
Here $m$ is in the covering equation and the projector is
$e_{\chi_0}$. We use its chosen real quotient over $K_N$ and
the single twist $\kappa_N^m$ on the generic family. The
constant character is trivial on the geometric fundamental
group, so \cite[Theorem~8.20]{GPRV} identifies the geometric
restriction of this effective Euler family with the same
cohomological rigid local system. Another compatible choice
of descent with the same cyclotomic restriction would differ
by a character of $F_N/K_N$, by Schur's lemma on the
cyclotomic subgroup. Such a choice affects the arithmetic
comparison character, while the cyclotomic trace calculation
uses the same projector. We therefore have two arithmetic
representations
\[
r_{\mathrm{HGM},\lambda_0},\ w^{(m)}_{\mathrm{RM},\lambda_0}:
\pi_1(U)\longrightarrow \mathrm{GL}_2(L)
\]
whose restrictions to $\pi_1(U_{\overline K_N})$ are isomorphic and absolutely irreducible.

We choose a nonzero geometric intertwiner after the preceding finite coefficient extension.  Concretely, since $\pi_1(U_{\overline K_N})$ is topologically finitely generated, an intertwiner is obtained as a nonzero solution of finitely many linear equations after enlarging $L$ if needed.  Thus the one-dimensional space
\[
\mathcal H:=\operatorname{Hom}_{\pi_1(U_{\overline K_N})}
\bigl(w^{(m)}_{\mathrm{RM},\lambda_0},r_{\mathrm{HGM},\lambda_0}\bigr)
\]
is defined over the chosen coefficient field, not merely over an unspecified algebraic closure.

\smallskip
\noindent\emph{Step 3.}
Consider the exact sequence
\[
1\longrightarrow \pi_1(U_{\overline K_N})
\longrightarrow \pi_1(U)
\longrightarrow G_{K_N}\longrightarrow1.
\]
By Schur's lemma, $\mathcal H$ is one-dimensional.  This is the same abstract descent mechanism recorded in \cite[Lemma~8.22]{GPRV}: two arithmetic rank-two representations with isomorphic irreducible geometric restrictions differ by a character of the base-field Galois group.  Concretely, the natural action of $\pi_1(U)$ on $\mathcal H$ is trivial on $\pi_1(U_{\overline K_N})$, hence factors through a character
\[
\nu_{\lambda_0}:G_{K_N}\longrightarrow L^{\times}.
\]
Equivalently,
\[
r_{\mathrm{HGM},\lambda_0}
\simeq
\nu_{\lambda_0}\otimes w^{(m)}_{\mathrm{RM},\lambda_0}
\]
on the generic arithmetic fundamental group.  Since $\nu_{\lambda_0}$ is obtained before any specialization, it is constant in the parameter $t$.

\smallskip
\noindent\emph{Step 4.}
For each $\xi\in U(\Q)\subset U(K_N)$, choose a geometric path from the generic base point to $\xi$.  It gives a specialization section
\[
s_\xi:G_{K_N}\longrightarrow \pi_1(U)
\]
well defined up to conjugation by $\pi_1(U_{\overline K_N})$.  Pulling the generic isomorphism back along $s_\xi$ yields
\[
\rho^{\eff}_{N,m,\xi,\lambda_0}
\simeq
\nu_{\lambda_0}\otimes W^{(m)}_{A_N(\xi),\lambda_0}.
\]
Smooth proper base change for the Euler and quotient
families commutes with the deck projector over $F_N$, the
quotient pullback and the fixed coefficient label. The
specialized effective Euler representation is therefore
the one used in Proposition~\ref{prop:GPRVinputs}(v).
Changing the path conjugates both two-dimensional
specializations by the same geometric element and leaves
the scalar character unchanged.  Thus the \emph{same} $\nu_{\lambda_0}$ occurs for every nonsingular rational fibre.

\smallskip
\noindent\emph{Step 5.}
Choose one nonsingular rational fibre $\xi_0$.  Both two-dimensional representations at $\xi_0$ are finitely ramified, de Rham with labelled Hodge--Tate weights $\{0,1\}$, and pure of weight one.  The intertwiner line is a subrepresentation of their Hom representation, so $\nu_{\lambda_0}$ is de Rham.  Twisting translates the labelled Hodge--Tate weights; equality of the two multisets $\{0,1\}$ forces every labelled weight of $\nu_{\lambda_0}$ to be zero.  The character is finitely ramified, and purity of the two realizations also gives Frobenius weight zero.  Lemma~\ref{lem:rankonezero} shows that $\nu_{\lambda_0}$ is the $\lambda_0$-adic realization of a finite-order algebraic Hecke character, hence of a finite-order algebraic Galois character $\nu^{(\lambda_0)}$.

This comparison is made on the common lisse locus at one fixed
coefficient prime. At prime level, the following calculation of the
two quotients identifies the generic character at every coefficient place.
\end{proof}

The appendix by Pacetti and Rodriguez-Villegas to
\cite[Theorem~A.4, Corollary~A.5 and Remark~15]{GMPFermat}
gives the Euler-to-plus comparison up to the cyclotomic quadratic
twist. We determine the character for the particular descent in
\Cref{def:effective-normalization} by tracking the involution and
the coefficient label through the quotient maps.

\begin{corollary}\label[corollary]{cor:prime-exact-twist}
Let $p\ge5$ be prime, $1\le m\le p-1$, and $\xi\in U(\Q)$.
Write $\delta_p=\delta_{F_p/K_p}$. At every coefficient prime $\lambda$,
after extending coefficients using the fixed embeddings, there are
isomorphisms
\[
 \rho^{\eff}_{p,m,\xi,\lambda}
 \simeq W^{(m)}_{A_p(1-\xi),\lambda}
 \simeq \delta_p\otimes W^{(m)}_{A_p(\xi),\lambda}.
\]
 In particular, the generic comparison character
in \Cref{thm:RMgeneral} is $\delta_p$ at every coefficient place.
\end{corollary}

\begin{proof}
In the Kummer coordinate of \Cref{def:effective-normalization}, write
$h(x)=x(1-tx)/(1-x)$, so $w^p=h(x)^m$. Choose integers $b,c$ with
$bm+cp=1$ and put $u=w^b h(x)^c$. Then $u^p=h(x)$ and $u^m=w$.
The equation for $x$ is $tx^2-(1+u^p)x+u^p=0$. With
$Y=2tx-(1+u^p)$, we obtain the hyperelliptic model
\[
 D_t:\quad Y^2=u^{2p}+(2-4t)u^p+1.
\]
The descent $(x,w)\mapsto(1/(tx),1/w)$ sends $u$ to $u^{-1}$ and
$Y$ to $-Y/u^p$, by the quadratic equation for $x$.
Put $j_\pm(u,Y)=(u^{-1},\pm Y/u^p)$, so the chosen descent uses $j_-$.
The respective invariant coordinates
$X=u+u^{-1}$ and $Z_\pm=Y(u\pm1)/u^{(p+1)/2}$ give
\[
 Z_\pm^2=(X\pm2)\bigl(f(X)+2-4t\bigr),
 \qquad f(u+u^{-1})=u^p+u^{-p}.
\]
They generate the invariant function fields, since
$u^2-Xu+1=0$ and $u,Z_\pm$ recover $Y$.
Thus the two quotients are $C_p^+(t)$ and $C_p^+(1-t)$, with
$X\mapsto-X$ on the second quotient because $f$ is odd.
Equivalently, $(u,Y)\mapsto(-u,Y)$ carries $D_t$ to $D_{1-t}$
and conjugates $j_-$ to $j_+$ there.
These are the quotient constructions of
\cite[Lemmas~A.1--A.2]{GMPFermat}, with the involution of the chosen
Euler descent specified above. The same two involution quotients
underlie Darmon--Mestre's isogeny between $A_p(t)$ and $A_p(1-t)$,
with their parameter equal to $2t-1$
\cite[Proposition~2.3]{DarmonMestre}.

Let $s(u,Y)=(\zeta_p u,Y)$ and $S=s^*$ on cohomology.
Since $j_\pm s j_\pm=s^{-1}$, the operator $S+S^{-1}$ acts on
the cohomology of each quotient. On the plus quotient, this is
the real-multiplication correspondence for $\tau_{p,1}$
in \cite[equation~(5) and \S3]{DarmonMestre}. In their quotient coordinates,
$(Y+Y/u^p)/g(X)=Z_+$ because
$g(X)=(u^p+1)/(u^{(p-1)/2}(u+1))$.
The map $u\mapsto-u$ commutes with $s$, so the
same correspondence identifies the labels on $C_p^+(1-t)$.
In the original Euler coordinate, $s$ multiplies $w$ by
$\zeta_p^m$, hence $S$ acts on the $e_{\chi_0}$-summand by
$\zeta_p^m$. The two eigenvalues $\zeta_p^{\pm m}$ select the
$\tau_{p,m}$-eigenspace of $S+S^{-1}$. Pullback identifies the
labelled cohomology of the two quotients with the $j_+^*$- and
$j_-^*$-invariant parts of that eigenspace, respectively.
Since $\kappa_p=1$, the $j_-^*$-invariant factor is precisely
the effective Euler realization in the statement.

The hyperelliptic involution of $D_t$ acts as $-1$ on $H^1$,
so $j_-^*=-j_+^*$ there. The operator $T=S-S^{-1}$
anticommutes with $j_+^*$ and interchanges the two invariant parts.
On the labelled eigenspace, its square is
$(\zeta_p^m-\zeta_p^{-m})^2$, which is nonzero. For
$\gamma\in G_{K_p(t)}$, conjugation sends $S$ to $S$ or $S^{-1}$
according to $\delta_p(\gamma)$, and therefore
$\gamma T\gamma^{-1}=\delta_p(\gamma)T$. It follows that $T$
identifies the $j_-^*$-invariant part with the quadratic twist of the
$j_+^*$-invariant part. The maps extend to the smooth projective
curves and specialize at every $t=\xi\in U(\Q)$, where the branch
points remain distinct. The calculation works with each of the
chosen coefficient embeddings. The generic intertwiner line of
\Cref{thm:RMgeneral} thus has character $\delta_p$.
\end{proof}

\begin{lemma}\label[lemma]{lem:promotion}
Let $\{\rho_\lambda\}$ be a semisimple compatible system over a
number field $E$, let $h$ be a cuspidal Hilbert eigenform, and let
$\nu$ be a finite-order algebraic character.  If, after enlarging
$E$, one has
\[
 \rho_{\lambda_0}\simeq
 \nu_{\lambda_0}\otimes\rho_{h,\lambda_0}
\]
at one coefficient prime, then
$\rho_\lambda\simeq\nu_\lambda\otimes\rho_{h,\lambda}$ for every
$\lambda$.
\end{lemma}

\begin{proof}
Fix $\lambda$. Consider primes outside the common exceptional set
of the two compatible systems and away from the residue
characteristics of $\lambda$ and $\lambda_0$. At each such prime,
compatibility identifies the Frobenius polynomial in $E[X]$ for
each system at $\lambda$ with its polynomial at $\lambda_0$.
The isomorphism at $\lambda_0$ equates the two polynomials there,
so they agree at $\lambda$ as well. Chebotarev density and
Brauer--Nesbitt now give the claimed isomorphism at $\lambda$,
since both representations are semisimple.
\end{proof}

\subsection{Deep-cusp geometry and the ordinary quotient}\label{sec:geometry}

Our local argument begins by specifying the exact rank-one quotient
needed for Skinner--Wiles modularity lifting~\cite[Theorem~A, \S4.5]{SkinnerWiles}.  We then use the plus curve to build a stable
model at the deep cusp and extract that quotient.  The residual and
global modularity arguments are deferred to \Cref{sec:modularity}.

\subsubsection{The nearly ordinary condition on RM factors}\label{subsec:DO}
At prime level, our application of Skinner--Wiles~\cite[Theorem~A, \S4.5]{SkinnerWiles} uses the deep-cusp condition $v_p(\xi)\ge3$ or $v_p(1-\xi)\ge3$.  The condition $\DO$ isolates the local representation-theoretic
input required by that lifting theorem.  Darmon's concluding remark~\cite[remark following Theorem~5.1]{DarmonFibres} is phrased in terms of ordinarity of the associated abelian variety and indicates a Skinner--Wiles strategy; our lifting argument is formulated on a particular two-dimensional real-multiplication factor, so we record the precise condition needed on that factor.  Definition~\ref{def:DO} makes this factorwise condition precise.

For an odd prime power $N=p^a$, the field $K_N$ has a unique place
$v$ above $p$.  Every automorphism
$\sigma_m(\zeta_N+\zeta_N^{-1})=\zeta_N^m+\zeta_N^{-m}$ preserves
$v$ and acts on $K_{N,v}$.

\begin{definition}[The nearly ordinary condition]\label[definition]{def:DO}
For the family $A_N$ fixed in \Cref{sec:RM}, put
\begin{equation}\label{eq:local-m-conjugate}
 V_{N,m,\xi,v}
 =V_p(A_N(\xi))\otimes_{K_{N,v},\sigma_m}K_{N,v}.
\end{equation}
We write $\DO_{N,m}(\xi)$ if this rank-two $K_{N,v}$-linear
representation has a $D_v$-stable exact sequence
\[
 0\longrightarrow V^+\longrightarrow V_{N,m,\xi,v}
 \longrightarrow V^-\longrightarrow0
\]
in which $V^-$ has rank one over $K_{N,v}$ and every labelled
Hodge--Tate weight of $V^-$ is zero.
\end{definition}

\begin{remark}[Role of $\DO$ in the prime-level argument]\label[remark]{rem:DO-intermediate}
Definition~\ref{def:DO} is the intermediate local condition used in the direct deep-cusp Skinner--Wiles argument.  For $p\ge5$, Proposition~\ref{prop:prime-deep-DO} proves it from
\[
v_p(\xi)\ge3\qquad\text{or}\qquad v_p(1-\xi)\ge3,
\]
and Theorem~\ref{thm:prime} then converts it into Hilbert modularity.  Thus the reader may view $\DO$ as the precise bridge between the stable reduction calculation and Skinner--Wiles.
\end{remark}

\begin{lemma}\label[lemma]{lem:DO-m-independence}
	Let $N=p^a$ be an odd prime power,
	let $(m,N)=1$, and let $\xi\in U(\Q)$.
	Then
	\[
	\DO_{N,m}(\xi)
	\Longleftrightarrow
	\DO_{N,1}(\xi).
	\]
	Indeed, scalar conjugation by $\sigma_m$
	carries the $D_v$-stable subquotients of
	$V_{N,1,\xi,v}$ to those of
	$V_{N,m,\xi,v}$, preserving their ranks
	and permuting their labelled Hodge--Tate
	weights.
\end{lemma}

\begin{proof}
For a $K_{N,v}$-linear representation $V$, the scalar twist
\[
{}^{\sigma_m}V:=V\otimes_{K_{N,v},\sigma_m}K_{N,v}
\]
is an exact autoequivalence of the category of finite-dimensional $K_{N,v}$-linear representations of $D_v$, with inverse given by $\sigma_m^{-1}$.  Therefore it carries stable subspaces, quotients, and exact sequences bijectively to their scalar-conjugates and preserves their $K_{N,v}$-ranks.  For a de Rham representation, the labelled Hodge--Tate multiplicities of ${}^{\sigma_m}V$ are those of $V$ with the labels permuted by $\sigma_m$.  Thus the property that a rank-one quotient has weight zero for every label is invariant under scalar conjugation.  The final equivalence follows from \eqref{eq:local-m-conjugate}.
\end{proof}

\begin{remark}[Darmon's ordinary-locus remark]\label[remark]{rem:DarmonDOstatus}
The remark following \cite[Theorem~5.1]{DarmonFibres} motivates the ordinary branch of the argument, but this paper does not assume a universal implication from a shallow divisibility condition on $\xi$ or $1-\xi$ to Definition~\ref{def:DO}.  Instead we prove the precise local assertion $\DO_{p,m}(\xi)$ on the explicit deep-cusp region by a stable-model calculation.  The local quotient used in the prime-level theorem is therefore supplied by the model constructed below.
\end{remark}

\begin{lemma}\label[lemma]{lem:localDO}
Let $L/\Q_p$ be finite and let $V$ be a two-dimensional de Rham
$L$-representation of a local decomposition group $D_v$.
Suppose that $V$ has a stable rank-one quotient $V^-$ with all
labelled weights zero.  In a basis adapted to its kernel,
\[
 V|_{D_v}\sim
 \begin{pmatrix}\Psi_1&*\\0&\Psi_2\end{pmatrix},
 \qquad \HT_\tau(\Psi_2)=0
\]
for every label $\tau$.  If $\bar\chi_2$ is the reduction of
$\Psi_2$ and $\widetilde{\bar\chi}_2$ is its Teichm\"uller lift,
then $
 \psi_2=\Psi_2\widetilde{\bar\chi}_2^{-1}
$
has pro-$p$ image and finite inertia.
\end{lemma}

\begin{proof}

The assumed stable rank-one quotient yields the
asserted triangular form upon choosing a basis
adapted to its kernel.  The category of de Rham representations is closed under subquotients, so $\Psi_2$ is a rank-one de Rham character.  For a rank-one representation, Tate's local criterion identifies the Hodge--Tate/de Rham character with a locally algebraic character on inertia; see \cite[Chapter~III, \S1.1, Proposition~2, and \S1.2, p.~III-7]{SerreAbelian}.  The locally algebraic part is determined by the labelled Hodge--Tate weights.  Since every labelled weight is zero, this part is unramified, and therefore $\Psi_2(I_v)$ is finite.

Choose a stable lattice.  The quotient $\psi_2=\Psi_2\widetilde{\bar\chi}_2^{-1}$ reduces to $1$, so its image lies in $1+\mathfrak m_L$, a pro-$p$ group.  Both $\Psi_2$ and the Teichm\"uller lift have finite inertia, and therefore so does $\psi_2$.  These are the local character conditions used in \cite[Section~4.5, Theorem~A]{SkinnerWiles}.
\end{proof}

\subsubsection{The prime-level plus family}

We use the untwisted family $A_p(t)=\operatorname{Jac}(C_p^+(t))$
fixed in \eqref{eq:pluscurve}.  Its real-multiplication action is
labelled on the generic family, before choosing a specialization.

The displayed plus family may be used uniformly for all $(m,p)=1$.  Indeed, if $\sigma_m\in\operatorname{Gal}(K_p/\Q)$ is the automorphism induced by
\[
\zeta_p+\zeta_p^{-1}\longmapsto \zeta_p^m+\zeta_p^{-m},
\]
then the admissible triple for $HD_{p,m}$ is the $\sigma_m$-conjugate of the triple for $HD_{p,1}$.  Accordingly, the $K_p$-linear rank-two realization attached to $m$ is obtained from the $m=1$ realization by scalar conjugation through $\sigma_m$.  Since $K_p$ has a unique prime $\mathfrak p$ above $p$, every $\sigma_m$ preserves $\mathfrak p$ and induces an automorphism of the local coefficient field $K_{p,\mathfrak p}$.  Thus scalar conjugation preserves $D_{\mathfrak p}$-stability, $K_{p,\mathfrak p}$-rank, and the labelled Hodge--Tate multiset.  Consequently, once the ordinary rank-one quotient is constructed for
the $m=1$ realization, its $\sigma_m$-conjugate provides the corresponding quotient for every $(m,p)=1$; this is the prime-level instance of Lemma~\ref{lem:DO-m-independence}.

\subsubsection{The stable model and toric reduction}\label{ss:stable-model}

\begin{lemma}\label[lemma]{lem:corrected-stable-model}
	Let $K_0=K_{p,\mathfrak p}$, and let
	$R=\OK_{K_0}$ be its complete valuation ring.
	 Put
	\[
	d=\frac{p-1}{2}\ge2,\qquad
	\omega_j=\zeta_p^j+\zeta_p^{-j},\qquad
	\varpi=2-\omega_1,
	\]
	and define
	\[
	r_j=\frac{2-\omega_j}{\varpi},
	\qquad
	P(u)=\prod_{j=1}^d(u-r_j).
	\]
	Then $r_j\in R^\times$ and
	$
	\bar r_j=j^2\in\F_p^\times.
	$
	In particular, $P(u)\in R[u]$, and the
	reductions of $0,r_1,\ldots,r_d$ are
	pairwise distinct.
	
	Let $0\ne T\in\mathfrak m_R$, and suppose
	that the generic fibre of
	\begin{equation}\label{eq:stable-model-v}
		v^2+uP(u)v+Tu=0
	\end{equation}
	is smooth. Then its smooth projective
	completion admits a proper flat stable
	model over $R$. The special fibre consists
	of two rational components meeting
	transversely at $d+1$ nodes. Its dual
	graph has two vertices joined by
	$d+1$ edges. Consequently, the Jacobian
	has purely toric reduction of rank $d$.
\end{lemma}

\begin{proof}
First note that
\[
2-\omega_j=(1-\zeta_p^j)(1-\zeta_p^{-j}),
\qquad
\varpi=(1-\zeta_p)(1-\zeta_p^{-1}).
\]
Hence
\[
r_j=
\frac{1-\zeta_p^j}{1-\zeta_p}\,
\frac{1-\zeta_p^{-j}}{1-\zeta_p^{-1}}.
\]
Each factor is a cyclotomic unit. Modulo the maximal ideal
generated by $1-\zeta_p$, both geometric sums reduce to $j$.  Therefore $r_j\in R^\times$ and $\bar r_j=j^2$.  If $1\le i,j\le d$ and $i^2\equiv j^2\pmod p$, then $i\equiv\pm j\pmod p$; the chosen range forces $i=j$.  Thus $0,\bar r_1,\ldots,\bar r_d$ are pairwise distinct.

Because $p$ is odd, put
\[
w=2v+uP(u).
\]
Equation~\eqref{eq:stable-model-v} becomes
\begin{equation}\label{eq:stable-model-w}
 w^2=u^2P(u)^2-4Tu.
\end{equation}
Let $P_h(U,Z)=Z^dP(U/Z)$ be the homogenization of $P$, and put
\[
\mathcal L=\mathcal O_{\mathbf P^1_R}(d+1),
\qquad
s_T=U^2P_h(U,Z)^2-4TUZ^{2d+1}
\in H^0(\mathbf P^1_R,\mathcal L^{\otimes2}).
\]
Define the relative double cover
\[
\mathcal C=
\underline{\operatorname{Spec}}_{\mathbf P^1_R}
\bigl(\mathcal O_{\mathbf P^1_R}\oplus\mathcal L^{-1}\bigr),
\]
where multiplication on $\mathcal L^{-1}\otimes\mathcal L^{-1}$ is induced by the section $s_T$.  Locally this is exactly the equation $W^2=s_T$.  Since the displayed algebra is locally free of rank two over $\mathbf P^1_R$, the map $\mathcal C\to\mathbf P^1_R$ is finite flat; hence $\mathcal C$ is proper and flat over $R$.  Its generic fibre is the smooth projective completion of
\eqref{eq:stable-model-w} and has genus $d$, since the branch
polynomial has degree $2d+2$ and the fibre is smooth by hypothesis.

Modulo $\mathfrak m_R$ one has
\[
\bar s_T=(UP_h(U,Z))^2,
\]
so the special fibre factors as
\[
(\bar W-UP_h(U,Z))(\bar W+UP_h(U,Z))=0.
\]
Thus the special fibre has two irreducible components
\[
C_+:\ \bar W=UP_h(U,Z),
\qquad
C_-:\ \bar W=-UP_h(U,Z),
\]
each isomorphic to $\mathbf P^1_{\F_p}$.  Its normalization is the disjoint union $C_+\sqcup C_-$.  The two components meet precisely where $UP_h(U,Z)=0$.  On the affine chart $Z=1$ these points are
\[
u=0,\bar r_1,\ldots,\bar r_d.
\]

These points are pairwise distinct, as shown above.  At each such point $u\bar P(u)$ has a simple zero, so after taking $u\bar P(u)$ as a local parameter the special fibre has completed local equation $XY=0$; hence every intersection is an ordinary transverse node.  At infinity $[U:Z]=[1:0]$ one has $UP_h(U,0)=U^{d+1}\ne0$, so the two components are disjoint there.  Consequently there are exactly $d+1$ nodes and no further singularities.

We have constructed a proper flat family with smooth generic fibre
and connected, reduced, nodal special fibre.  Since each rational component meets the other in $d+1\ge3$ points, the special fibre is stable, and hence $\mathcal C/R$ is a stable model of the generic fibre.  Its dual graph $\Gamma$ has two vertices and $d+1$ edges, so
\[
\operatorname{rank}H_1(\Gamma,\Z)=(d+1)-2+1=d.
\]
To identify the N\'eron special fibre, we pass to a regular
semistable model, since the stable total space need not be regular.
After strict henselian base change, write the valuation ring as
$R'$.  A node has completed local equation $xy=a$ with
$0\ne a\in\mathfrak m_{R'}$.  Absorbing a unit
gives $xy=\varpi^n$.  For $n>1$, blowing up $(x,\varpi)$ has
one chart $\varpi=xz$, where the strict transform is
$y=x^{n-1}z^n$ and $xz=\varpi$, and another chart
$x=\varpi z$, where $zy=\varpi^{n-1}$.  The first chart is
regular semistable and the second decreases the exponent.
Induction resolves the node by a chain of rational components of
multiplicity one.  These modifications subdivide the graph's
edges and preserve its first homology.

The resulting regular model is proper and flat. Its special fibre
is reduced and geometrically connected, and its generic fibre
remains smooth and geometrically integral.  Its local rings are
factorial, its fibre multiplicities are one, and
$H^0(\mathcal C_{\mathrm{reg}},\mathcal O)=R'$.  The two rational points at infinity of the monic even-degree
model also provide a degree-one zero-cycle on the generic fibre.  Thus the hypotheses
of \cite[Expos\'e~IX, \S12.1, (12.1.10)--(12.1.12),
pp.~465--468]{SGA7I} apply to this regular model.
Together with \cite[Expos\'e~IX, \S12.3, (12.3.7),
p.~472]{SGA7I}, they identify the torus character lattice of the
N\'eron identity component with the first homology of the
semistable graph.  Every component normalization has genus zero,
so the abelian part vanishes.  The toric rank is $d$ and descends
to the original residue field.
\end{proof}

\begin{proposition}\label[proposition]{prop:prime-deep-DO}
Let $p\ge5$ be prime, $1\le m\le p-1$, and let $\xi=A/B\in U(\Q)$
be in lowest terms.  If
\begin{equation}\label{eq:prime-deep-cusp}
 v_p(\xi)\ge3\qquad\text{or}\qquad v_p(1-\xi)\ge3,
\end{equation}
equivalently $p^3\mid A$ or $p^3\mid(B-A)$, then
$\DO_{p,m}(\xi)$ holds.
\end{proposition}

\begin{proof}
We work over $K_0=K_{p,\mathfrak p}$ and its complete valuation ring $R=\OK_{K_0}$.  Put $d=(p-1)/2$, write
\[
\omega_j=\zeta_p^j+\zeta_p^{-j},\qquad
\varpi=2-\omega_1,
\]
and normalize $\ord_{\mathfrak p}(\varpi)=1$ at the unique prime $\mathfrak p\mid p$ of $K_p$.  Then $\ord_{\mathfrak p}(p)=d$.  For the plus model one has the standard factorization used in Darmon's Mumford-uniformization calculation \cite[proof of Proposition~1.16]{DarmonRigid}
\[
f(x)+2=(x+2)g_0(x)^2,
\qquad
g_0(x)=\prod_{j=1}^{d}(x+\omega_j).
\]
Writing the original $y$-coordinate as $y_0$ and setting
\[
y_0=2y+(x+2)g_0(x)
\]
turns the equation into
\begin{equation}\label{eq:corrected-mumford-start}
 y^2+(x+2)g_0(x)y+t(x+2)=0.
\end{equation}
Now set
\[
x=\varpi u-2,\qquad y=\varpi^{d+1}v,
\qquad
P(u)=\prod_{j=1}^{d}\left(u-\frac{2-\omega_j}{\varpi}\right).
\]
Since $x+2=\varpi u$ and $g_0(\varpi u-2)=\varpi^dP(u)$, equation~\eqref{eq:corrected-mumford-start} becomes
\[
\varpi^{2d+2}v^2+\varpi^{2d+2}uP(u)v+t\varpi u=0.
\]
After division by $\varpi^{2d+2}$ we obtain the scaled equation
\begin{equation}\label{eq:corrected-mumford-scaled}
 v^2+uP(u)v+\widetilde t\,u=0,
 \qquad \widetilde t=\frac{t}{\varpi^{2d+1}}
                         =\frac{t}{\varpi^p}.
\end{equation}
The substitution therefore gives the exponent $2d+1=p$.  Appendix~\ref{app:scaling} explains the difference between this
exponent and the scaled parameter printed by Darmon. The present
proof uses only the equation derived above.

Assume $p^3\mid A$.  Then $p\nmid B$ and
\[
\ord_{\mathfrak p}(\xi)=d\,v_p(A)\ge3d,
\]
so
\[
\ord_{\mathfrak p}(\widetilde t)
\ge 3d-p=\frac{p-3}{2}>0.
\]
Hence $\widetilde t$ belongs to the maximal ideal.  The original fibre is nonsingular by hypothesis, so the generic
fibre of \eqref{eq:corrected-mumford-scaled} is smooth.  Lemma~\ref{lem:corrected-stable-model}, applied with $T=\widetilde t$, now gives stable reduction with two rational components meeting in $d+1$ nodes and therefore purely toric Jacobian reduction of toric rank $d$.

Put $A=A_p(\xi)$.  Let $\mathcal T$ be the toric part of the N\'eron special fibre of
$A$, and let $\mathcal T'$ be that for the dual abelian variety.
Put $M=X^*(\mathcal T')$.  The purely toric case of the functorial
$p$-adic filtration gives
\[
 0\longrightarrow X_*(\mathcal T)\otimes_\Z\Q_p(1)
 \longrightarrow V_p(A)
 \longrightarrow M\otimes_\Z\Q_p\longrightarrow0.
\]
For this sequence, including the case in which the auxiliary prime
equals the residue characteristic, see
\cite[Expos\'e~IX, (5.5.7)--(5.5.8) and Proposition~5.6,
pp.~379--380]{SGA7I}. The corresponding rigid-analytic
uniformization of degenerating curves (compare~\cite{Mumford1972})
and the Tate-module sequence are described in
\cite[Expos\'e~IX, (14.1.7), p.~507, and (14.2.2),
p.~510]{SGA7I}.  The base is complete, the generic characteristic
is zero, and the reduction is semistable and purely toric, as
required there.

The sequence is $D_{\mathfrak p}$-stable and is preserved by real
multiplication. Functoriality under endomorphisms is given in
\cite[Expos\'e~IX, \S7.2.6, p.~407, and \S8.2,
p.~416]{SGA7I}.  Both lattices have rank $d$.  The quotient
$M\otimes\Q_p$ inherits a unital action of
$K_p\otimes_\Q\Q_p=K_0$, and
\[
 \dim_{\Q_p}(M\otimes\Q_p)=d=[K_0:\Q_p].
\]
Because $K_0$ is a field and the quotient is nonzero, the unital action
is faithful.  The dimension calculation gives
\[
 \dim_{K_0}(M\otimes_{\Z}\Q_p)=1.
\]
Thus the quotient has the coefficient rank required in Definition~\ref{def:DO}.  The torus
$\mathcal T'$ splits over a finite extension, so Galois acts
through a finite group on its character lattice $M$.  All labelled
Hodge--Tate weights of the quotient are zero.  This proves
$\DO_{p,1}(\xi)$, and scalar conjugation gives
$\DO_{p,m}(\xi)$.

If $p^3\mid(B-A)$, the preceding argument applies to $1-\xi$.
By \Cref{cor:prime-exact-twist}, after extending coefficients the
covariant factors at $\xi$ and $1-\xi$ are related by the twist
$\delta_p$. The weight-zero quotient is a quotient of the
covariant Tate representation. Its dual is the weight-zero
subrepresentation of the cohomological dual. Twisting preserves
the labelled Hodge--Tate weights of the covariant filtration
and gives the required quotient at $\xi$ over the extended field.
To descend the filtration, choose a finite Galois extension
$L/K_0$ over which these comparisons are defined.  The resulting
stable line in $V_{p,m,\xi,\mathfrak p}\otimes_{K_0}L$ has every
labelled weight $-1$, and the quotient has every labelled weight
zero.  A stable line with all weights $-1$ is unique: two distinct
such lines would span the representation, forcing both weights
to be $-1$ at every label, contrary to $\{-1,0\}$.
Coefficient conjugation permutes the labels and preserves this
property, so the line is fixed by $\Gal(L/K_0)$.  It descends to a
$K_0$-line, whose quotient has all labelled weights zero.
Thus $\DO_{p,m}(\xi)$ holds over the coefficient field required
in Definition~\ref{def:DO} at the second cusp as well.
\end{proof}

\subsection{Residual Galois representations and Hilbert modularity}\label{sec:modularity}

The geometry of \Cref{sec:geometry} supplies a local nearly ordinary
quotient.  We now verify the residual characters and the remaining
hypotheses of the residually reducible modularity-lifting theorem.

\begin{lemma}\label[lemma]{lem:labelled-RM-compat}
Fix a nonsingular rational fibre $A_p(\xi)/K_p$ and a coefficient
label $m$.  At a prime $\mathfrak q$ of good reduction, the
geometric Frobenius polynomial of the two-dimensional labelled
RM factor has algebraic coefficients independent of $\lambda$,
for coefficient characteristic different from that of
$\mathfrak q$.  In particular,
\[
 \frac{\det V^{(m)}_\lambda(\Frob_{\mathfrak q})}
      {\eps_\lambda(\Frob_{\mathfrak q})}
\]
is independent of $\lambda$ under the fixed coefficient embeddings.
\end{lemma}

\begin{proof}

The real multiplication by $K_p$ is defined over
the base field, so its action on the Tate module
commutes with the action of the absolute Galois
group of that field.  After passage to a number field $E$ containing the Galois closure of $K_p$, the compatible cohomological system attached to $H^1(A_p(\xi))$ decomposes by coefficient idempotents.  Write the idempotent selecting the $m$-labelled factor as
\[
e_m=\sum_i b_{m,i}a_i,
\]
with $b_{m,i}\in E$ and $a_i\in\operatorname{End}^0_{K_p}(A_p(\xi))$.  At a good prime $\mathfrak q$, the $a_i$ extend to the good reduction and commute with Frobenius.  For every $n\ge1$ and every coefficient prime $\lambda$ away from the residue characteristic of $\mathfrak q$,
\[
\operatorname{tr}\bigl(e_m\Frob_{\mathfrak q}^{\,n}\mid H^1\bigr)
=\sum_i b_{m,i}\operatorname{tr}\bigl(a_i\Frob_{\mathfrak q}^{\,n}\mid H^1\bigr).
\]
Each composite $a_i\Frob_{\mathfrak q}^{\,n}$ is a rational algebraic endomorphism of the reduction (after clearing denominators if necessary).  The characteristic-polynomial theorem for endomorphisms of abelian varieties therefore makes its trace independent of the auxiliary prime; see \cite[Chapter~I, Proposition~10.20]{MilneAV}.  Hence the displayed trace of $e_m\Frob_{\mathfrak q}^{\,n}$ is algebraic and independent of $\lambda$ under the fixed embeddings.  Taking $n=1,2$ and using, for a two-dimensional representation,
\[
\det(F)=\frac{(\operatorname{tr}F)^2-\operatorname{tr}(F^2)}{2},
\]
shows that the trace and determinant of $W^{(m)}_\lambda(\Frob_{\mathfrak q})$ are compatible.  Since $V^{(m)}_\lambda=(W^{(m)}_\lambda)^\vee$, its Frobenius determinant is the inverse and is compatible as well.  Dividing by the compatible cyclotomic value gives the final assertion.
\end{proof}

\begin{lemma}\label[lemma]{lem:det-rigidity}
Fix a labelled two-dimensional compatible RM Tate factor of
$A_p(\xi)$.  Suppose that its integral residual factors have
determinant $\bar\eps_\ell$ for infinitely many odd auxiliary
primes $\ell\ne p$.  Assume that its cohomological dual has
labelled Hodge--Tate weights $\{0,1\}$ and is pure of
geometric-Frobenius weight one.  Equivalently, the covariant factor
has weights $\{-1,0\}$ and geometric-Frobenius weight $-1$.
Then its $p$-adic determinant is exactly $\eps_p$.
\end{lemma}

\begin{proof}
By \Cref{lem:labelled-RM-compat}, for each good prime
$\mathfrak q$ of $K_p$ the algebraic number
\[
 d_{\mathfrak q}:=
 \frac{\det V^{(m)}_\lambda(\Frob_{\mathfrak q})}
 {\eps_\lambda(\Frob_{\mathfrak q})}
\]
is independent of the auxiliary coefficient prime $\lambda$ after
transport through the \emph{same} labelled coefficient embedding.
For a fixed coefficient prime, the quotient
$\psi_\lambda=\det V^{(m)}_\lambda\,\eps_\lambda^{-1}$
is a finitely ramified de Rham character of labelled Hodge--Tate
weight zero and Frobenius weight zero.  By
\Cref{lem:rankonezero} it has finite order.  Therefore
$d_{\mathfrak q}$ is an algebraic root of unity.

For each auxiliary prime $\ell$ in the hypothesis, choose a
coefficient prime $\lambda\mid\ell$ at which the RM action and a
stable lattice are defined.  Exclude the finitely many residual
characteristics dividing the denominators used in the labelled
idempotent, the residue characteristic of $\mathfrak q$, and any
other finite set of bad primes.  Reduction of the integral
characteristic polynomial gives
\[
 \det\bar V^{(m)}_\lambda(\Frob_{\mathfrak q})
 =\bar\eps_\ell(\Frob_{\mathfrak q}),
 \qquad d_{\mathfrak q}\equiv1\pmod\lambda.
\]
A fixed nontrivial root of unity in a number field can be
congruent to $1$ modulo only finitely many prime ideals, since its
difference from $1$ is a nonzero algebraic integer.  Hence
$d_{\mathfrak q}=1$ at each good $\mathfrak q$.
By the Chebotarev density theorem and continuity,
the equality at Frobenius elements implies
\[
\det V^{(m)}_p=\eps_p.
\]
 Reduction with respect to the
$\mathfrak p$-adic Tate lattice then gives the same determinant
modulo $\mathfrak p$.
\end{proof}

\begin{lemma}\label[lemma]{lem:RMtorsion}
Let $\mathfrak p$ be the unique prime of $K_p$ above $p$.
For every nonsingular rational fibre of the untwisted plus family,
the two-dimensional module $A_p(\xi)[\mathfrak p]$ has a nonzero
$G_{K_p}$-fixed vector and determinant $\bar\eps_p$.  Its
characteristic-zero covariant RM factor has determinant $\eps_p$.
\end{lemma}

\begin{proof}
Darmon's notation $J_p^+[\mathfrak p]$ denotes the two-dimensional
residue-field component at the unique prime $\mathfrak p\mid p$.
In the final parenthesis of the proof of his Theorem~2.6, Darmon
notes that the plus family has a $K_p(t)$-rational point $P$ of order $p$
\cite[p.~431]{DarmonRigid}.

Use the global element
\[
\varpi=(1-\zeta_p)(1-\zeta_p^{-1})=2-\zeta_p-\zeta_p^{-1}\in\OK_{K_p}.
\]
It generates the unique prime $\mathfrak p$ of $K_p$ above $p$.  Since the real multiplication is defined over $K_p(t)$, every power of $\varpi$ acts as a global endomorphism.  Because $p\OK_{K_p}$ is a power of $(\varpi)$, some power of $\varpi$ kills $P$.  If $j\ge1$ is minimal with $\varpi^jP=0$, then $Q=\varpi^{j-1}P$ is nonzero, $K_p(t)$-rational and killed by $\varpi$.  Hence $Q\in A_p[\mathfrak p]$ and spans a trivial Jordan--H\"older constituent of the two-dimensional residual component.  Properness extends $Q$ over the connected nonsingular base $U=\mathbf P^1\setminus\{0,1,\infty\}$.  Since $A_p[\mathfrak p]$ is finite \'etale over $U$, its equalizer with the identity section is open and closed.  Thus $Q$ remains nonzero on every nonsingular fibre.

It remains to identify the determinant on the same family.  In the notation of \cite{DarmonMestre}, the relevant curve is
\[
C_2(s):\qquad y^2=(x+2)(f(x)-2s).
\]
The substitution $s=2t-1$ gives exactly \eqref{eq:pluscurve},
because $f(x)-2(2t-1)=f(x)+2-4t$. For the arithmetic action on the
auxiliary division-point factor of $J_2(s)=\operatorname{Jac}(C_2(s))$,
Darmon--Mestre give
\[
\det(\rho_2)=\chi_{p_{\rm aux}}
\]
in \cite[Section~4, printed p.~309, following the extension of
$\rho_i$ from equation~(6)]{DarmonMestre}. Here $r=p$ is the denominator prime, $p_{\rm aux}=\ell$
is the auxiliary prime, and
$\chi_{p_{\rm aux}}$ is the mod-$\ell$ cyclotomic character.

Take any auxiliary prime $\ell\ge5$ with $\ell\ne p$, a coefficient
prime $\lambda\mid\ell$, and a splitting extension $L/E_\lambda$
as in \Cref{lem:RM-coefficient-labels}, with residue field $k_L$.
Let $\bar\iota_m:\OK_{K_p}\to k_L$ be the reduction of $\iota_m$,
and take the residue map $\varphi$ of Darmon--Mestre to be
$\bar\iota_m$ with codomain restricted to its image.
Since $K_p$ is unramified at $\ell$, the split coefficient
idempotents are integral. After scalar extension from
$\operatorname{im}\bar\iota_m$ to $k_L$, the factor of equation~(6)
is $J_2(s)[\ell]\otimes_{\OK_{K_p},\bar\iota_m}k_L$, the reduction
of the same $m$-labelled Tate factor. Restricting to a nonsingular
fibre gives residual determinant $\bar\eps_\ell$ for that label in
\Cref{lem:labelled-RM-compat}. These infinitely many auxiliary primes
supply the hypothesis of \Cref{lem:det-rigidity}, which gives the
\emph{exact} characteristic-zero identity
\[
 \det V_p=\eps_p,
 \qquad \det A_p(\xi)[\mathfrak p]=\bar\eps_p.
\]
Here the second equality uses the integral $\mathfrak p$-adic
Tate lattice, rather than reducing a rational idempotent.
For geometric Frobenius, $\eps_p(\Frob_{\mathfrak q})
=(N\mathfrak q)^{-1}$ on the covariant Tate factor and
$\det W_p(\Frob_{\mathfrak q})=N\mathfrak q$ on its
cohomological dual, as required by the weight-two convention.
\end{proof}

\begin{lemma}\label[lemma]{lem:prime-absolute-irred}
For $p\ge5$, $1\le m\le p-1$, and $\xi\in U(\Q)$, the effective
GPRV specialization and its corresponding covariant RM factor
are absolutely irreducible at the $p$-adic realization.
\end{lemma}

\begin{proof}
Apply the argument of \cite[Theorem~10.1]{GPRV} directly to the
chosen Euler quotient. At prime level $\kappa_p=1$, so the effective
factor comes from $H^1$ of that smooth proper quotient and is pure
of weight one. The argument uses this purity with the projector of
\Cref{def:effective-normalization}, whose Frobenius normalization
is computed directly in \Cref{prop:GPRVinputs}(v).

Suppose there is an invariant line over $\overline{\Q}_p$. It is
defined over a finite extension of coefficients, and its character
$\chi$ is de Rham above $p$ and finitely ramified. After adjoining
all the coefficient embeddings of $K_p$, Tate's local algebraicity
criterion expresses the character on sufficiently small local unit
subgroups above $p$ as a product of integral powers of the embeddings,
as in the proof of \Cref{lem:rankonezero}. Write $n_\tau$ for these
exponents. At each finite place away from $p$ the inertia image of
$\chi$ is finite. On a finite-index subgroup of the totally positive
global units, global reciprocity therefore gives
$\prod_\tau\tau(u)^{n_\tau}=1$. Via the corresponding real embeddings,
Dirichlet's unit theorem implies that all $n_\tau$ are equal.
The labelled Hodge--Tate weights are thus a common integer $h$.
By \Cref{lem:rankonezero}, $\chi\eps_p^h$ has finite order.
At a good prime $\mathfrak q$ away from $p$, of norm $Q$, the
Frobenius eigenvalue on the line has absolute value $Q^h$, since
geometric Frobenius acts on $\eps_p$ by $Q^{-1}$. Purity requires
absolute value $Q^{1/2}$, which is impossible for $h\in\Z$.
Finally \Cref{cor:prime-exact-twist} and duality give absolute
irreducibility of the covariant RM factor.
\end{proof}

\begin{proposition}\label[proposition]{prop:primeresidual}
For every $\xi\in U(\Q)$, the residual covariant and
cohomological RM factors satisfy
\[
 \bar V_\xi^{\ssr}\simeq\mathbf1\oplus\bar\eps_p,
 \qquad
 \bar W_\xi^{\ssr}\simeq\mathbf1\oplus\bar\eps_p^{-1}.
\]
The effective GPRV specialization therefore has
\[
 \bar\rho^{\eff,\ssr}_{p,m,\xi,p}
 \simeq\bar\delta_p\otimes
       (\mathbf1\oplus\bar\eps_p^{-1}).
\]
In each case the ratio of the two characters is
$\bar\eps_p^{\pm1}$, whose fixed field over $K_p$ is
$K_p(\zeta_p)=\Q(\zeta_p)$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:RMtorsion}, the residual covariant RM Tate component has a trivial Jordan--H\"older constituent and cyclotomic determinant, hence semisimplification $\mathbf1\oplus\bar\eps_p$. Dualizing gives $\mathbf1\oplus\bar\eps_p^{-1}$ on $W$. By \Cref{cor:prime-exact-twist}, passage to the effective Euler realization multiplies both constituents by $\bar\delta_p$ and preserves their ratio.
\end{proof}

\begin{lemma}\label[lemma]{lem:primeordinary}
Assume $\DO_{p,m}(\xi)$.  In a suitable basis the covariant RM
factor has
\[
 V_\xi|_{D_{\mathfrak p}}\sim
 \begin{pmatrix}\Psi_1&*\\0&\Psi_2\end{pmatrix},
 \qquad \HT_\tau(\Psi_2)=0
\]
for every label $\tau$.  If $\bar\chi_2$ is the reduction of
$\Psi_2$, then
$\Psi_2\widetilde{\bar\chi}_2^{-1}$ has pro-$p$ image and
finite inertia.
\end{lemma}

\begin{proof}
The condition $\DO_{p,m}(\xi)$ is precisely the existence of
the rank-one quotient of weight zero.  Apply Lemma~\ref{lem:localDO}.  No divisibility hypothesis is used in this representation-theoretic implication.
\end{proof}

\subsubsection{Skinner--Wiles}
We apply \cite[Theorem~A, \S4.5]{SkinnerWiles}. In the
notation of that theorem, in addition to characteristic-zero
absolute irreducibility and finite ramification, we check: the base field and the field cut out by the residual character ratio are abelian over $\Q$; the ratio is odd; its restriction to every decomposition group above $p$ is nontrivial; the representation is nearly ordinary with the weight-zero quotient satisfying the stated pro-$p$/finite-inertia condition; and the determinant is finite order times $\eps_p^{k-1}$.  In our application the ratio of the two residual characters has exact order $2$ on the decomposition group above $p$, which is stronger than the required nontriviality.
\Needspace{31\baselineskip}
\begin{proposition}\label[proposition]{prop:SW-checklist}
Let $p\ge5$ and $\xi\in U(\Q)$ satisfy $\DO_{p,m}(\xi)$.
The covariant RM representation $V_\xi$ satisfies the hypotheses
of \cite[\S4.5, Theorem~A]{SkinnerWiles} with weight $k=2$.
\end{proposition}

\begin{proof}
The following table records the required hypotheses and where
they are established. We then verify the character conditions directly.

\begin{center}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.39\linewidth}>{\raggedright\arraybackslash}p{.49\linewidth}@{}}
\toprule
\textbf{Skinner--Wiles hypothesis} & \textbf{Verification in this paper}\\
\midrule
Totally real base field and abelianity conditions &
$K_p=\Q(\zeta_p)^+$ is totally real and abelian over $\Q$;
the residual ratio cuts out $\Q(\zeta_p)$ over $K_p$
(\Cref{prop:primeresidual}).\\
Finite ramification, de Rham regularity, weight $2$ &
Abelian-variety Tate realization, with the labelled weights and
normalization of \Cref{prop:GPRVinputs,rem:automorphic-dictionary}.\\
Characteristic-zero absolute irreducibility & 
\Cref{lem:prime-absolute-irred}.\\
Residual decomposition and oddness &
$\bar V^{\rm ss}=\mathbf1\oplus\bar\eps_p$;
$\bar\eps_p(c)=-1$ at each real place
(\Cref{prop:primeresidual}).\\
Distinguished local residual characters &
$\bar\eps_p|_{D_{\mathfrak p}}$ has order $2$, since
$\Q_p(\zeta_p)/K_{p,\mathfrak p}$ is quadratic.\\
Nearly ordinary local quotient and its character &
\Cref{lem:primeordinary,lem:localDO}; the quotient has
labelled Hodge--Tate weight $0$, and the normalized quotient
has pro-$p$ image and finite inertia.\\
Determinant &
$\det V_\xi=\eps_p$ by
\Cref{lem:RMtorsion,lem:det-rigidity}; thus the
weight-$2$ finite-order determinant condition holds.\\
\bottomrule
\end{tabular}
\end{center}

The base $K_p$ is totally real and abelian over $\Q$.
The Tate representation is finitely ramified and de Rham, and
Lemma~\ref{lem:prime-absolute-irred} gives absolute
irreducibility.  Its covariant labelled weights are $\{-1,0\}$.

By Proposition~\ref{prop:primeresidual}, its residual
semisimplification is $\mathbf1\oplus\bar\eps_p$.  The ratio of
these characters cuts out $\Q(\zeta_p)$, which is abelian over
$\Q$, and takes value $-1$ at every complex conjugation.  At the
unique place $\mathfrak p\mid p$, this ratio has exact order two,
since $\Q_p(\zeta_p)/K_{p,\mathfrak p}$ is quadratic.  In
particular, the two local residual characters are distinct.

Lemma~\ref{lem:primeordinary} supplies the nearly ordinary
filtration.  Choose a $G_{K_p}$-stable
$\mathcal O_{K_{p,\mathfrak p}}$-lattice $\Lambda\subset V_\xi$,
and let $q:V_\xi\twoheadrightarrow V_\xi^-$ be the
$D_{\mathfrak p}$-equivariant rank-one quotient supplied by
Lemma~\ref{lem:primeordinary}. The image $q(\Lambda)$ is a
$D_{\mathfrak p}$-stable lattice in $V_\xi^-$, and reduction
modulo the maximal ideal identifies its character with a
constituent of $\overline{\Lambda}|_{D_{\mathfrak p}}$.
Order the residual characters so that $\bar\chi_2$
is the reduction of the weight-zero quotient.  Its quotient
character after division by the Teichm\"uller lift has pro-$p$
image and finite inertia, as required.  Finally,
$\det V_\xi=\eps_p$ by Lemma~\ref{lem:RMtorsion}, which is the
determinant condition with $k=2$ and trivial finite-order factor.
These verify the global, residual, and local hypotheses of the
cited theorem in the normalization of
Remark~\ref{rem:automorphic-dictionary}.
\end{proof}

\begin{remark}\label[remark]{rem:whySW}
The semisimplification of the prime-level residual RM
representation is a direct sum of characters, up to a common
finite-order twist
$
\mathbf1\oplus\bar\eps_p.
$
Their ratio cuts out $\Q(\zeta_p)$ and has order $2$ at the
prime above $p$. This is the setting of the residually reducible,
nearly ordinary lifting theorem of Skinner--Wiles
\cite[Theorem~A, \S4.5]{SkinnerWiles}.  More recent residually reducible lifting theorems do not by themselves construct the rank-one ordinary filtration; the local geometry proved above is still needed to supply it.  Thus $\DO$ records a genuine local input, while Proposition~\ref{prop:prime-deep-DO} proves that input on the explicit deep-cusp region used in the modularity proof.
\end{remark}

\begin{theorem}\label{thm:prime}
Let $p\ge5$, $1\le m\le p-1$, and $\xi\in U(\Q)$.
If $\DO_{p,m}(\xi)$ holds, there is a parallel-weight-two
cuspidal Hilbert automorphic representation $\Pi_{p,m,\xi}$
over $K_p$ such that
\[
 \rho^{\eff}_{p,m,\xi,\lambda}
 \simeq r^{\mathrm{coh}}_{\Pi_{p,m,\xi},\lambda}
\]
for every coefficient prime $\lambda$.
\end{theorem}

\begin{proof}
We apply the theorem of Skinner--Wiles
\cite[Theorem~A, \S4.5]{SkinnerWiles} to the $p$-adic
real-multiplication component $V_\xi$ of the Darmon abelian variety.  The hypotheses and their verification are listed in
\Cref{prop:SW-checklist}. Characteristic-zero absolute irreducibility
follows from \Cref{lem:prime-absolute-irred}. By
\Cref{prop:primeresidual}, after ordering the residual characters we have
\[
\bar V_\xi^{\ssr}=\bar\chi_1\oplus\bar\chi_2,\qquad
\bar\chi_1\bar\chi_2^{-1}=\bar\eps_p^{\pm1}.
\]
Thus $K_p$ and the field cut out by the quotient,
\[
K_p(\bar\chi_1\bar\chi_2^{-1})=\Q(\zeta_p),
\]
are abelian over $\Q$.  The quotient takes the value $-1$ at every complex conjugation.
At the unique place above $p$, it has exact order $2$ because $\Q_p(\zeta_p)/K_{p,\mathfrak p}$ is the nontrivial quadratic subextension.  In particular
\[
(\bar\chi_1\bar\chi_2^{-1})|_{D_{\mathfrak p}}\ne1,
\]
which is the local distinguishedness hypothesis in
\cite[Theorem~A, \S4.5]{SkinnerWiles}.

Lemma~\ref{lem:primeordinary} gives the exact nearly ordinary local form
required by the lifting theorem~\cite[Theorem~A, \S4.5]{SkinnerWiles}.  We order the residual characters so that $\bar\chi_2$ is the reduction of the weight-zero quotient.  Finally, Lemma~\ref{lem:RMtorsion} gives $\det V_\xi=\eps_p$,
so the determinant condition holds with $k=2$ and trivial finite-order
factor.  Thus all the conditions of
\cite[Theorem~A, \S4.5]{SkinnerWiles} are verified.
It gives a parallel-weight-two cuspidal Hilbert representation $\pi$.
Let $\eta_p$ be the quadratic Hecke character with
$\eta_p(\varpi_{\mathfrak q})=\delta_p(\Frob_{\mathfrak q})$
at unramified places, as in Remark~\ref{rem:automorphic-dictionary}.
Choose a common number field $E$ containing the images of $K_p$
and the Hecke fields of $\pi$ and its quadratic twist
$\pi\otimes\eta_p$. Choose the embeddings and a place $\lambda_0$
of $E$ above $p$ through the lifting isomorphism. After extending
the labelled Tate factor $V_\xi$ to $E_{\lambda_0}$, we have
\[
 V_\xi\simeq(r^{\mathrm{coh}}_{\pi,\lambda_0})^\vee.
\]
Duality gives $W_\xi\simeq r^{\mathrm{coh}}_{\pi,\lambda_0}$, and
\Cref{cor:prime-exact-twist} gives
\[
 \rho^{\eff}_{p,m,\xi,\lambda_0}
 \simeq\delta_p\otimes r^{\mathrm{coh}}_{\pi,\lambda_0}.
\]

Set $\Pi_{p,m,\xi}=\pi\otimes\eta_p$. This twist preserves
cuspidality and parallel weight two and satisfies
\[
 r^{\mathrm{coh}}_{\Pi_{p,m,\xi},\lambda_0}
 \simeq\delta_p\otimes r^{\mathrm{coh}}_{\pi,\lambda_0}.
\]
Thus the required identification holds at the chosen $p$-adic
realization.  Lemma~\ref{lem:promotion} gives it at every
coefficient prime.
\end{proof}

\begin{theorem}\label{thm:prime-deep-modular}
Let $p\ge5$ be prime, $1\le m\le p-1$, and let $\xi=A/B\in U(\Q)$
be in lowest terms.  If
\[
 v_p(\xi)\ge3\qquad\text{or}\qquad v_p(1-\xi)\ge3,
\]
equivalently $p^3\mid A$ or $p^3\mid(B-A)$, then there is a
parallel-weight-two cuspidal Hilbert automorphic representation
$\Pi_{p,m,\xi}$ over $K_p$ with
\[
 \rho^{\eff}_{p,m,\xi,\lambda}
 \simeq r^{\mathrm{coh}}_{\Pi_{p,m,\xi},\lambda}
\]
for every coefficient prime $\lambda$.
\end{theorem}

\begin{proof}
Proposition~\ref{prop:prime-deep-DO} gives $\DO_{p,m}(\xi)$, and Theorem~\ref{thm:prime} applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:intro-RM-automorphy}]
Proposition~\ref{prop:prime-deep-DO} proves $\DO_{p,m}(\xi)$.
In the proof of Theorem~\ref{thm:prime}, the Skinner--Wiles
lifting theorem~\cite[Theorem~A, \S4.5]{SkinnerWiles}
supplies $\pi$ and the isomorphism
$V_\xi\simeq(r^{\mathrm{coh}}_{\pi,\lambda_0})^\vee$ over
$E_{\lambda_0}$ with the coefficient choices made there.
Dualizing gives assertion \textup{(i)}. The exact comparison of
\Cref{cor:prime-exact-twist} identifies the character with $\delta_p$,
and the 
twisting by $\eta_p$ gives the required
isomorphism at $\lambda_0$.
Lemma~\ref{lem:promotion} extends this
isomorphism to every coefficient prime
$\lambda$, proving assertion \textup{(ii)}.
\end{proof}

\begin{remark}\label[remark]{rem:Azon-priority}
Azon's Definition~4.1 sets $\nu_p=v_p(s_0(s_0-1))$ using the
rational valuation normalized by $v_p(p)=1$. The valuation at
$\mathfrak p=(2-\zeta_p-\zeta_p^{-1})$ instead satisfies
$v_{\mathfrak p}(x)=\frac{p-1}{2}v_p(x)$ for $x\in\Q^\times$.
With $s_0=\xi$, the condition $\nu_p>2$ in
\cite[Theorem~5.6]{AzonDarmon} is exactly the depth-three condition
of \Cref{thm:prime-deep-modular}. Indeed, a positive valuation of
$\xi(1-\xi)$ is the valuation of exactly one of $\xi$ and $1-\xi$.

Azon's theorem concerns the plus system with the twisting data and
standing hypotheses of \cite[\S3.4]{AzonDarmon}. His Section~5 adds
Hypothesis~4, which asks for a rational prime $q\ne p$ with
$v_q(\xi(\xi-1))>0$. The auxiliary prime is used for the minus
family in the proof of his Proposition~5.4. The proof of his
Theorem~5.6 uses residual reducibility of the plus system, toric
reduction at the prime above $p$, and Skinner--Wiles.

For $\xi=p^3/(p^3+1)$, one has $v_p(\xi)=3$
and
\[
 v_q(\xi(\xi-1))=-2v_q(p^3+1)\le0
 \qquad(q\ne p),
\]
so this family lies outside Hypothesis~4. In particular,
$p=5$ and $\xi=125/126$ give $\xi(\xi-1)=-125/126^2$.
For a rational deep-cusp parameter $\xi=A/B$ with $B>0$, take
Azon's denominator-clearing parameter to be
\[
 \delta_{\Q}=\prod_{q\mid B}q^{\lceil v_q(B)/p\rceil}.
\]
Then $\delta_{\Q}^p(2-4\xi)$ is integral. If $q\nmid B$, then
$\xi$ and $2-4\xi$ are $q$-integral and $\delta_{\Q}$ is a
$q$-adic unit. At a prime $q\mid B$,
$v_q(\xi(\xi-1))=-2v_q(B)$, and if $p\mid v_q(B)$ then
$v_q(\delta_{\Q}^{2p}\xi(\xi-1))=0$. Every negative value of
$v_2(\xi(\xi-1))$ is therefore even. These observations verify the conditions
of \cite[Definition~3.18 and Hypotheses~1--3]{AzonDarmon}.
For $\xi=125/126$ the choice is $\delta_{\Q}=42$.

At the prime above $p$, Azon's local calculation gives toric
reduction with a unit twisting parameter at the cusp near $0$
and a uniformizer twist at the cusp near $1$
\cite[proof of Theorem~4.3, cases 2.a--2.b]{AzonDarmon}.
The lifting argument therefore applies, and a quadratic twist
transfers modularity to the untwisted plus system. In the present
proof, \Cref{prop:prime-deep-DO} constructs the stable model and the
ordinary quotient directly. Together with the exact comparison of
\Cref{cor:prime-exact-twist}, this gives the coefficient-labelled
McCarthy--Hilbert Hecke trace identity throughout the rational
depth-three locus of \Cref{thm:intro-main}.
\end{remark}

\subsection{Proof of the hypergeometric--Hecke trace theorem}\label{sec:finitefield-modularity}

We now pass from the automorphic Galois representation to the
finite-field value, keeping track of the residue degree in
$F_p/K_p$.

\begin{proof}[Proof of Theorem~\ref{thm:intro-main}]
Fix $\xi$ in the stated locus and a prime $\mathfrak q\nmid p$ of
$K_p$.  Let $\mathfrak P\mid\mathfrak q$ in $F_p$ satisfy the
good-unit condition, and put $f=f(\mathfrak P/\mathfrak q)$.
Choose a coefficient prime $\lambda$ away from the residue
characteristic.  Theorem~\ref{thm:prime-deep-modular} gives
\[
 \rho^{\eff}_{p,m,\xi,\lambda}
 \simeq r^{\mathrm{coh}}_{\Pi_{p,m,\xi},\lambda}.
\]

\Cref{prop:GPRVinputs}(v) gives unramifiedness and the exact trace
formula for the chosen Euler realization at $\mathfrak P$.
Since $F_p/K_p$ is
unramified at every finite $\mathfrak q\nmid p$, the local inertia
groups at $\mathfrak P$ and $\mathfrak q$ coincide after compatible
choices of places.  The representation is therefore unramified
at $\mathfrak q$ as well.  In the unramified quotient,
$\Frob_{\mathfrak P}$ maps to $\Frob_{\mathfrak q}^{\,f}$.
Using \eqref{eq:finite-trace-basic}, we obtain
\[
 \mathcal F_{\mathfrak P}(HD_{p,m};\xi)
 =\operatorname{tr}\!\left(
 r^{\mathrm{coh}}_{\Pi_{p,m,\xi},\lambda}
 (\Frob_{\mathfrak q})^f\right).
\]
We use local--global compatibility away from the residue
characteristic of $\lambda$ in the geometric reciprocity convention
\cite[Introduction, equation~(1), p.~242]{Skinner2009}.
For a parallel-weight-two cuspidal $\Pi$ in this normalization,
the Frobenius-semisimplified Weil--Deligne representation of
$r^{\mathrm{coh}}_{\Pi,\lambda}$ at $\mathfrak q$ is the local
Langlands parameter of
$\Pi_{\mathfrak q}\otimes|\cdot|_{\mathfrak q}^{-1/2}$,
after extension of scalars. Unramifiedness of the Galois
representation gives trivial inertia and zero monodromy in
this parameter. Thus the local component of $\Pi_{p,m,\xi}$
at $\mathfrak q$ is unramified, and the geometric-Frobenius
polynomial is its normalized Hecke polynomial. To identify its
constant term, use the $p$-adic place $\lambda_0$ from
Theorem~\ref{thm:intro-RM-automorphy}, which is away from the
residue characteristic of $\mathfrak q$. By
\Cref{lem:RMtorsion}, the labelled Tate factor has determinant
$\eps_p$. Duality gives determinant $\eps_p^{-1}$ on its
cohomological dual, and twisting by $\eta_p$ multiplies the
determinant by the square of a quadratic character. Hence
\[
 \delta_{\mathfrak q}(\Pi_{p,m,\xi})
 =\det r^{\mathrm{coh}}_{\Pi_{p,m,\xi},\lambda_0}
   (\Frob_{\mathfrak q})
 =\eps_p(\Frob_{\mathfrak q})^{-1}=N\mathfrak q.
\]
The normalized Hecke polynomial is therefore
\[
 X^2-a_{\mathfrak q}(\Pi_{p,m,\xi})X+N\mathfrak q,
\]
with roots $\alpha_{\mathfrak q},\beta_{\mathfrak q}$.  Then
\begin{equation}\label{eq:finitefield-hecke-master}
 \mathcal F_{\mathfrak P}(HD_{p,m};\xi)
 =\alpha_{\mathfrak q}^{\,f}+\beta_{\mathfrak q}^{\,f}.
\end{equation}
Since $F_p/K_p$ is quadratic, $f\in\{1,2\}$.  For $f=1$,
\begin{equation}\label{eq:finitefield-hecke-d1}
 \mathcal F_{\mathfrak P}(HD_{p,m};\xi)
 =a_{\mathfrak q}(\Pi_{p,m,\xi}).
\end{equation}
For $f=2$, Newton's identity gives
\begin{equation}\label{eq:finitefield-hecke-d2}
 \mathcal F_{\mathfrak P}(HD_{p,m};\xi)
 =a_{\mathfrak q}(\Pi_{p,m,\xi})^2-2N\mathfrak q.
\end{equation}
The coefficient embeddings are those fixed in the arithmetic
comparison, so these are equalities of the specified algebraic
values. The same power sums may also be evaluated using the
untwisted RM form $\pi$ of \Cref{thm:intro-RM-automorphy}.
At each of these primes $\eta_p$ and $\Pi_{p,m,\xi}$ are unramified,
so $\pi$ is unramified as well. Since $\delta_p$ is trivial on
$G_{F_p}$, twisting multiplies both Hecke roots by a sign satisfying
$\eta_p(\varpi_{\mathfrak q})^f=1$.
\end{proof}

\begin{example}\label[example]{ex:p5-numerical-check}
Take $p=5$, $m=1$, and $\xi=125$.  Then $K_5=\Q(\sqrt5)$ and
\[
C_5^+(125):\quad
 y^2=(x+2)\bigl(x^5-5x^3+5x+2-500\bigr).
\]
The rational primes $11$ and $41$ are congruent to $1$ modulo $5$,
so they split completely in $F_5=\Q(\zeta_5)$. Choose primes
$\mathfrak P_{11}\mid11$ and $\mathfrak P_{41}\mid41$ of $F_5$
for which the order-five characters satisfy
\[
A_{\mathfrak P_{11},1}(2)=\zeta_5,\qquad
A_{\mathfrak P_{41},1}(6)=\zeta_5,
\]
where $2$ and $6$ are primitive roots modulo $11$ and $41$, respectively.  With $\zeta_5=e^{2\pi i/5}$, the exact cyclotomic evaluations are
\[
 \mathcal F_{\mathfrak P_{11}}=-1-\zeta_5^2-\zeta_5^3,\qquad
 \mathcal F_{\mathfrak P_{41}}=2+5\zeta_5^2+5\zeta_5^3.
\]
By \Cref{lem:mccarthy-euler}, the corresponding McCarthy values are
\begin{equation}\label{eq:p5-direct-hg-values}
 \mathcal F_{\mathfrak P_{11}}(HD_{5,1};125)=\frac{\sqrt5-1}{2},
 \qquad
 \mathcal F_{\mathfrak P_{41}}(HD_{5,1};125)=\frac{-1-5\sqrt5}{2}.
\end{equation}
These values can be checked independently on the RM curve.  Point counting gives
\[
\#C_5^+(125)(\F_{11})=13,\qquad
\#C_5^+(125)(\F_{11^2})=163,
\]
so its reciprocal genus-two Frobenius polynomial is
\[
L_{11}(T)=1+T+21T^2+11T^3+121T^4
=
(1-aT+11T^2)(1-a'T+11T^2),
\]
with
\[
\{a,a'\}=\left\{\frac{-1+\sqrt5}{2},\frac{-1-\sqrt5}{2}\right\}.
\]
Likewise
\[
\#C_5^+(125)(\F_{41})=43,\qquad
\#C_5^+(125)(\F_{41^2})=1783,
\]
and
\[
L_{41}(T)=1+T+51T^2+41T^3+1681T^4
=
(1-bT+41T^2)(1-b'T+41T^2),
\]
with
\[
\{b,b'\}=\left\{\frac{-1+5\sqrt5}{2},\frac{-1-5\sqrt5}{2}\right\}.
\]
The point counts give unordered pairs of conjugate RM traces.
The primes split in $F_5/K_5$, so the quadratic character in
\Cref{cor:prime-exact-twist} takes the value $1$ there. With the
specified characters, \eqref{eq:p5-direct-hg-values} selects the
labelled trace from each pair.

\smallskip
\noindent\textbf{Residue degree two at $19$.}
Since $19\equiv-1\pmod 5$, the prime $19$ splits in $K_5$, and each
prime above it is inert in $F_5/K_5$. Take
$k=\F_{19}[u]/(u^2-2)$ and $g=2+u$, which has order $360$.
Choose the prime $\mathfrak P$ of $F_5$ for which $\zeta_5$ reduces
to $g^{72}=7+10u$ in $k$. The power-residue convention gives
$A=\chi_{\mathfrak P}$ with $A(g)=\zeta_5$. For $t=125\equiv11\pmod{19}$,
among $x\in k\setminus\{0,1,t^{-1}\}$ the values of
$A(x(1-tx)/(1-x))$ are $\zeta_5^j$ with multiplicities
$96,63,68,68,63$ for $j=0,1,2,3,4$. As $A(-1)=1$,
\Cref{lem:mccarthy-euler} gives
\begin{align*}
\mathcal F_{\mathfrak P}(HD_{5,1};125)
 &= -96-63(\zeta_5+\zeta_5^4)-68(\zeta_5^2+\zeta_5^3)\\
 &= -33-5(\zeta_5^2+\zeta_5^3)
  = \frac{-61+5\sqrt5}{2}.
\end{align*}

Counting points on the plus curve, including the two points at
infinity, gives
\[
\#C_5^+(125)(\F_{19})=25,\qquad
\#C_5^+(125)(\F_{19^2})=423.
\]
The conjugate RM traces $c,c'$ satisfy $c+c'=20-25=-5$ and
$c^2+c'^2-4\cdot19=362-423=-61$. Thus
\[
\{c,c'\}
=\left\{\frac{-5+\sqrt5}{2},\frac{-5-\sqrt5}{2}\right\},
\qquad
\{c^2-2\cdot19,c'^2-2\cdot19\}
=\left\{\frac{-61-5\sqrt5}{2},\frac{-61+5\sqrt5}{2}\right\}.
\]
For $\mathfrak q=\mathfrak P\cap\OK_{K_5}$, the McCarthy value
selects the power trace belonging to the RM trace $(-5-\sqrt5)/2$.
The Hecke character $\eta_5$ takes the value $-1$ at
$\varpi_{\mathfrak q}$, so the Hecke trace of $\Pi_{5,1,125}$ is
$(5+\sqrt5)/2$. Its Hecke polynomial has constant term $19$, and
its trace of Frobenius squared is again $(-61+5\sqrt5)/2$, as in
\eqref{eq:finitefield-hecke-d2}.
\end{example}

For generalized Fermat equations, one may ask which specializations
arising in Darmon's approach lie in the two deep-cusp regions and
whether the plus-family modularity argument yields applications
for parameters outside Azon's Hypothesis~4
\cite{DarmonRigid,AzonDarmon}.

\appendix
\section{The scaling calculation and Darmon's printed formula}\label{app:scaling}

This appendix records a discrepancy in a cited source without
conflating it with the local ordinary-quotient argument.  The proof itself uses the scaled equation
\eqref{eq:corrected-mumford-scaled}, derived directly in
\Cref{prop:prime-deep-DO}.

\begin{remark}[Comparison with the printed scaling in Darmon]\label[remark]{rem:Darmon-conductor-correction}
The stated substitution does not yield the displayed scaled parameter in the proof of \cite[Proposition~1.16]{DarmonRigid}.  With $d=(p-1)/2$ and $\varpi=2-\omega$, that proof states
\[
x=\varpi u-2,\qquad y=\varpi^{d+1}v,
\]
whereas its displayed scaled equation uses a parameter proportional to $t/\varpi^d$.  Applying those stated substitutions to the preceding equation gives
\[
\varpi^{2d+2}v^2+\varpi^{2d+2}uP(u)v+t\varpi u=0,
\]
so division by $\varpi^{2d+2}$ yields $t/\varpi^{2d+1}=t/\varpi^p$.  Thus the exponent $d$ in the printed displayed parameter is not obtained from the stated substitution unless an additional change of variables is supplied.  The present paper uses only the directly substituted equation \eqref{eq:corrected-mumford-scaled}; no assertion about a weaker cusp follows from the printed exponent.

In particular, $v_p(t)=2$ gives $\ord_{\mathfrak p}(t/\varpi^p)=-1$, whereas $v_p(t)\ge3$ gives $\ord_{\mathfrak p}(t/\varpi^p)>0$.  Thus $p^3$ is the sharp uniform integral threshold supplied by this explicit scaling argument: depth two does not place the scaled parameter in the maximal ideal, while depth three does for every $p\ge5$.  This does not assert that $p^3$ describes the full ordinary locus; shallower specializations may be ordinary for reasons not detected by this stable model.  In particular, the present calculation does not certify a general depth-two locus.

We also separate this stable-reduction statement from the known erratum concerning the conductor assertion in Darmon's Proposition~1.16.  Azon--Curc\'o-Iranzo--Khawaja--Maistret--Mocanu point out that Proposition~1.16(1), as a conductor statement for the Fermat families, is inaccurate as stated and that an appropriate uniformizer twist is needed to obtain the claimed conductor exponents \cite[Section~1.3]{AzonConductor}.  Our argument neither uses those conductor exponents nor claims that the displayed substitution repairs that conductor theorem.  It uses only the explicit untwisted equation above in the stated deep-cusp regime, constructs its stable special fibre directly, and extracts the toric rank and weight-zero quotient from that model.  Accordingly, the exponent comparison $t/\varpi^p$ is solely the consequence of the displayed change of variables
and does not replace the separate conductor correction.
\end{remark}

\section*{Acknowledgments}
We thank Professor Ken Ono for his valuable guidance
and encouragement. We are also grateful to
AxiomProver team for their assistance with the
automated formalization of the proof in Lean and for their
helpful suggestions, which improved the manuscript.

\section*{Data Availability Statement}

No datasets were generated or analyzed during the
current study.

\section*{Code Availability}

The Lean 4 formalization associated with this work
is available in the public GitHub repository
\url{https://github.com/MT200024/hilbert-modularity-paper-i-}.

\end{document}